\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{minusc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Gibbs states of Ising models with random ferromagnetic couplings},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, random couplings, dilute Ising model, random currents, Gibbs states, metastates, random-cluster model}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Ed}{\mathcal E}
\newcommand{\G}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\cM}{\mathcal M}
\newcommand{\bP}{\mathbf P}
\newcommand{\bE}{\mathbf E}
\newcommand{\bQ}{\mathbf Q}
\newcommand{\1}{\mathbf 1}
\newcommand{\free}{\mathrm{f}}
\newcommand{\Eb}{\overline{E}}
\newcommand{\bk}[1]{\langle #1\rangle}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\not\leftrightarrow}
\newcommand{\bd}{\partial}
\newcommand{\Fl}{\mathfrak f}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\title{\bfseries Gibbs states of Ising models\\ with random ferromagnetic couplings}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25613221}}
\begin{document}
\maketitle
\begin{abstract}
We consider the Ising model on \(\Z^d\) with random couplings \(J_e\ge0\) of finite range, whose law is stationary and ergodic. We assume that the edges with \(J_e>0\) form at most one infinite cluster. This includes all independent and identically distributed nearest-neighbour couplings, in particular the dilute Ising model. We prove that at every temperature, for almost every choice of the couplings, the free state is the equal mixture of the plus and the minus state, and the free and the wired random-cluster measures agree. Wouts had proved that the averaged random-cluster measures agree at all but countably many temperatures. That there are no exceptional temperatures was stated as a conjecture by Bodineau, Graham and Wouts, and several results on phase coexistence in the dilute model exclude these temperatures. It follows that the averaged magnetization is a continuous function of the temperature except possibly at the critical point, and that for couplings with a finite mean the averaged energy is continuous at all temperatures. If the couplings are independent and identically distributed, or have a finite mean, then every translation-covariant Gibbs state is a mixture of the plus and the minus state with a constant weight, and every translation-covariant metastate is supported on such mixtures. This is a counterpart at positive temperature of a theorem of Wehr and Wasielak on ground states. The proofs extend an argument with random currents by Raoufi. No lower bound on the couplings is needed, because the argument is carried out for the joint law of the couplings and the currents.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(d\ge1\), and let \(\Ed\) be the set of the unordered pairs \(e=xy\) of different vertices of \(\Z^d\) with \(|x-y|\le r\), where \(|x|=\max_i|x_i|\) and the range \(r\ge1\) is fixed. The elements of \(\Ed\) are called edges. We consider the Ising model with spins \(\sigma_x=\pm1\), \(x\in\Z^d\), without a magnetic field, and with random couplings \(J=(J_e)_{e\in\Ed}\), \(0\le J_e<\infty\). The formal Hamiltonian is \(-\sum_{e=xy}J_e\sigma_x\sigma_y\). At inverse temperature \(\beta>0\) the couplings are \(\beta J=(\beta J_e)\). Let \(\Prob\) be the law of \(J\), and \(\E\) the expectation. For \(t\in\Z^d\) let \(\tau_t\) be the translation by \(t\). It acts on couplings by \((\tau_tJ)_{e+t}=J_e\), and in the same way on spins and on other configurations. Let \(\G_J\) be the graph with vertex set \(\Z^d\) and the edges with \(J_e>0\). We assume the following.
\begin{enumerate}
\item[(A1)] \(\Prob\) is invariant and ergodic under the translations \(\tau_t\), \(t\in\Z^d\).
\item[(A2)] \(\Prob\)-almost surely \(\G_J\) has at most one infinite cluster.
\end{enumerate}
The nearest-neighbour model is included, because we can take \(J_e=0\) for the other edges. If the couplings of the nearest-neighbour edges are independent and identically distributed, then (A1) and (A2) hold, whatever the distribution is. Indeed, the edges with \(J_e>0\) are then the open edges of independent bond percolation, where the infinite cluster is unique \cite{BK}. This contains the dilute Ising model, where \(J_e\) is \(1\) with probability \(p\) and \(0\) otherwise. (A2) also holds if \(J_e>0\) almost surely for all nearest-neighbour edges. In that case the couplings can have any dependence that is allowed by (A1). For example, \(J_e\) may be a quasi-periodic function of the position with a random phase. We do not assume that the couplings are bounded, that they have moments, or that they are bounded away from \(0\).

Let \(\bk\cdot^\free_J\), \(\bk\cdot^+_J\) and \(\bk\cdot^-_J\) be the infinite-volume states with couplings \(J\) and with free, plus and minus boundary conditions, and let \(\phi^0_J\) and \(\phi^1_J\) be the free and the wired random-cluster (FK-Ising) measure. The definitions are recalled in Section~\ref{se:prel}. For finite \(A\subset\Z^d\) let \(\sigma_A=\prod_{x\in A}\sigma_x\), and for \(e=xy\) let \(\sigma_e=\sigma_x\sigma_y\).

\begin{theorem}\label{th:free}
Assume \textup{(A1)} and \textup{(A2)}, and let \(\beta>0\). Then for \(\Prob\)-almost every \(J\)
\[
 \bk\cdot^\free_{\beta J}=\tfrac12\bigl(\bk\cdot^+_{\beta J}+\bk\cdot^-_{\beta J}\bigr)\qquad\text{and}\qquad\phi^0_{\beta J}=\phi^1_{\beta J}.
\]
Equivalently, \(\bk{\sigma_A}^\free_{\beta J}=\bk{\sigma_A}^+_{\beta J}\) for all finite \(A\subset\Z^d\) with \(|A|\) even.
\end{theorem}

The exceptional set of couplings may depend on \(\beta\). We do not prove that for almost every \(J\) the equalities hold at all temperatures simultaneously.

For independent and identically distributed couplings \(J_e\in[0,1]\) on the nearest-neighbour edges, Wouts \cite[Theorem~2.3]{Wo1} proved that the set
\[
 \mathcal N=\Bigl\{\beta\ge0:\ \lim_\Lambda\E\,\phi^0_{\Lambda,\beta J}\ne\lim_\Lambda\E\,\phi^1_{\Lambda,\beta J}\Bigr\}
\]
is at most countable, for random-cluster measures with any cluster weight \(q\ge1\). For the dilute Ising model Bodineau, Graham and Wouts \cite[Section~2.2]{BGW} state the conjecture that \(\mathcal N\) is empty. In their definition the density of the infinite cluster takes the place of the measures. The set defined in this way is contained in \(\mathcal N\), so Theorem~\ref{th:free} proves the conjecture.

\begin{corollary}\label{co:N}
If \(q=2\), then \(\mathcal N=\emptyset\), for every distribution of the independent and identically distributed couplings.
\end{corollary}

For \(\beta=0\) all edges are closed. The normalization of \(\beta\) in these papers is different, but this does not matter here. The condition \(\beta\notin\mathcal N\), or the equality of the free and the wired cluster density that follows from it if there is percolation in slabs, is a hypothesis in several results on the dilute Ising model: in the results of Wouts on the coarse graining \cite[Theorem~5.10]{Wo1}, on phase coexistence and the Wulff construction \cite[Theorems~1.15 and~1.16]{Wo2} and on slow Glauber dynamics \cite[Theorems~2.2 and~2.5]{Wo3}, and in the result of Bodineau, Graham and Wouts on metastability \cite{BGW}. By Corollary~\ref{co:N} it is always satisfied. The other hypotheses of these theorems remain. One of them is that \(\beta\) is larger than the threshold for percolation in slabs. Another one is needed in \cite[Theorems~2.2 and~2.5]{Wo3} and for the almost sure version of \cite[Theorem~1.16]{Wo2}: \(\beta\) must not be in a second set \(\mathcal N_I\), which is also at most countable and is defined by the lower large deviations of the surface tension. We prove nothing about \(\mathcal N_I\).

The second consequence is that the energy has no jump. Let \(\Ed_0\) be the finite set of the edges \(\{0,x\}\in\Ed\) for which the first nonzero coordinate of \(x\) is positive. Every edge has exactly one translate in \(\Ed_0\). Let \(\Lambda_L=\{1,\dots,L\}^d\), let \(E(\Lambda)\) be the set of the edges with both ends in \(\Lambda\), and let \(Z^\#_{\Lambda,J}\) be the partition function with boundary condition \(\#\).

\begin{theorem}\label{th:cont}
Assume \textup{(A1)} and \textup{(A2)}.
\begin{enumerate}
\item[\textup{(i)}] Let \(\beta>0\). For \(\Prob\)-almost every \(J\) and all finite \(A\) with \(|A|\) even, the functions \(\beta'\mapsto\bk{\sigma_A}^\free_{\beta'J}\) and \(\beta'\mapsto\bk{\sigma_A}^+_{\beta'J}\) are continuous at \(\beta'=\beta\). The averages \(\E\bk{\sigma_A}^\free_{\beta J}=\E\bk{\sigma_A}^+_{\beta J}\) are continuous functions of \(\beta\in(0,\infty)\).
\item[\textup{(ii)}] Suppose that \(\E J_e<\infty\) for all \(e\in\Ed_0\). Then the function
\[
 u(\beta)=\sum_{e\in\Ed_0}\E\bigl[J_e\bk{\sigma_e}^+_{\beta J}\bigr]=\sum_{e\in\Ed_0}\E\bigl[J_e\bk{\sigma_e}^\free_{\beta J}\bigr]
\]
is continuous on \((0,\infty)\), and for \(\Prob\)-almost every \(J\) we have for all \(\beta>0\) and for \(\#\in\{\free,+\}\)
\[
 \lim_{L\to\infty}L^{-d}\sum_{e\in E(\Lambda_L)}J_e\bk{\sigma_e}^\#_{\beta J}=u(\beta),\qquad
 \lim_{L\to\infty}L^{-d}\log Z^\#_{\Lambda_L,\beta J}=\log2+\int_0^\beta u(s)\,ds .
\]
In particular the quenched pressure is continuously differentiable in \(\beta\).
\end{enumerate}
\end{theorem}

\emph{What this says for a single choice of the couplings.} The energy per site is \(-u(\beta)\). By (ii) it is, for almost every \(J\), a continuous function on the whole half-line. For the energy of a single edge the statement is weaker. By (i), for every fixed \(\beta\) almost surely no local energy has a jump at \(\beta\), but the exceptional set of \(J\) may depend on \(\beta\). For fixed \(J\) the functions in (i) are nondecreasing, so they have at most countably many jumps. We do not exclude that for typical \(J\) there are temperatures, depending on \(J\), at which some local correlations have a jump. By (ii) the jumps of \(J_e\bk{\sigma_e}^+_{\beta J}\) at such a temperature have spatial average \(0\).

For the magnetization we have the usual weaker statement. Let \(m(\beta)=\E\bk{\sigma_0}^+_{\beta J}\) and \(\beta_c=\inf\{\beta>0:m(\beta)>0\}\in[0,\infty]\).

\begin{theorem}\label{th:mag}
Assume \textup{(A1)} and \textup{(A2)}. The function \(m\) is continuous on \((0,\infty)\) except possibly at \(\beta_c\). If \(\beta>\beta_c\), then for \(\Prob\)-almost every \(J\) the states \(\bk\cdot^+_{\beta'J}\) converge weakly to \(\bk\cdot^+_{\beta J}\) as \(\beta'\to\beta\). If \(0<\beta_c<\infty\), then \(m\) is continuous at \(\beta_c\) if and only if \(m(\beta_c)=0\).
\end{theorem}

Finally we consider all Gibbs states that depend on \(J\) in a translation-covariant way. Let \(\cM\) be the set of the probability measures on \(\{\pm1\}^{\Z^d}\) with the weak topology. A \emph{covariant metastate} for \(\Prob\) is a measurable map \(J\mapsto\kappa_J\) to the probability measures on \(\cM\) such that for \(\Prob\)-almost every \(J\), \(\kappa_J\)-almost every element of \(\cM\) is a Gibbs state for the couplings \(J\), and \(\kappa_{\tau_tJ}\) is the image of \(\kappa_J\) under \(\tau_t\) for all \(t\). If \(\kappa_J\) is the unit mass at \(\mu_J\), then \(J\mapsto\mu_J\) is called a \emph{covariant Gibbs state}. We need a third assumption. For \(K>0\) let \(\cC_K(x)\) be the cluster of \(x\) in the graph of the edges with \(J_e>K\), with \(x\in\cC_K(x)\).
\begin{enumerate}
\item[(A3)] \(\E J_e<\infty\) for all \(e\in\Ed_0\), or there is a \(K<\infty\) with \(\E|\cC_K(0)|<\infty\).
\end{enumerate}
The second alternative holds if the couplings are independent and \(\Prob\) is translation invariant, without any condition on moments. Indeed, if \(K\) is large, then every edge has \(J_e>K\) with a small probability, and the expected number of self-avoiding paths of such edges from \(0\) is finite.

\begin{theorem}\label{th:meta}
Assume \textup{(A1)}, \textup{(A2)} and \textup{(A3)}.
\begin{enumerate}
\item[\textup{(i)}] Let \(J\mapsto\mu_J\) be a covariant Gibbs state. Then there is a constant \(\lambda\in[0,1]\) such that \(\mu_J=\lambda\bk\cdot^+_J+(1-\lambda)\bk\cdot^-_J\) for \(\Prob\)-almost every \(J\).
\item[\textup{(ii)}] Let \(J\mapsto\kappa_J\) be a covariant metastate. Then there is a probability measure \(\rho\) on \([0,1]\) such that for \(\Prob\)-almost every \(J\) the measure \(\kappa_J\) is the image of \(\rho\) under \(\lambda\mapsto\lambda\bk\cdot^+_J+(1-\lambda)\bk\cdot^-_J\).
\end{enumerate}
\end{theorem}

The theorem applies to \(\beta J\) for every \(\beta>0\), since (A1), (A2) and (A3) hold for \(\beta J\) if they hold for \(J\). Of course \(\lambda\) and \(\rho\) may depend on \(\beta\). Metastates were introduced by Aizenman and Wehr \cite{AW} and by Newman and Stein \cite{NS} to describe the limits of finite-volume states in disordered systems. The analogue at zero temperature is due to Wehr and Wasielak \cite{WW}. They consider independent and identically distributed positive nearest-neighbour couplings whose distribution has no atoms and has a finite mean, or satisfies a weaker condition on the tail \cite[Theorems~1 and~4]{WW}, and prove that every covariant metastate on the ground states is supported on the two constant configurations. In a remark they say that it would be interesting to prove an analogue for positive temperatures, with the plus and the minus state in place of the constant configurations, and they add: ``This does not appear to be straightforward.'' Theorem~\ref{th:meta} is such an analogue, but not word for word. The remark asks for a proof that every metastate is supported on the plus and the minus state themselves. This is false if the two states are different: the free state is a covariant Gibbs state, the unit mass at the free state is a covariant metastate, and by Theorem~\ref{th:free} the free state is the equal mixture. So one has to admit mixtures. If \(\kappa_J\) is supported on extremal Gibbs states for almost every \(J\), then by Theorem~\ref{th:meta}(ii) it is supported on the plus and the minus state, as in the remark. Of the hypotheses in \cite{WW} we keep the stationarity and the ergodicity. Independence is replaced by (A2) and (A3), the couplings may be zero, their distribution may have atoms, and for independent couplings there is no condition on the tail. The condition on the tail can also be removed at zero temperature, see Proposition~\ref{pr:zero}.

For periodic boundary conditions one does not need metastates. Let \(|A|\) be even, and let \(\Lambda'\) be the set of the \(x\in\Lambda_L\) such that all edges in \(\Ed\) with the end \(x\) are in \(E(\Lambda_L)\). If \(A\subset\Lambda'\), then the correlation \(\bk{\sigma_A}\) in \(\Lambda_L\) with periodic boundary conditions, and with any nonnegative couplings on the additional edges, is between \(\bk{\sigma_A}^\free_{\Lambda_L,J}\) and \(\bk{\sigma_A}^+_{\Lambda',J}\). This follows from the inequalities of Griffiths, because the second value is obtained if all vertices in \(\Lambda_L\setminus\Lambda'\) are coupled by infinite couplings. So by Theorem~\ref{th:free}, for \(\Prob\)-almost every \(J\) the periodic states converge to \(\frac12(\bk\cdot^+_J+\bk\cdot^-_J)\) if the boxes are centred at the origin.

\subsection{On the assumptions}

\emph{\textup{(A2)} cannot be omitted.} Let \(d=3\), let \(J_e=K\) for the nearest-neighbour edges in the planes \(\Z^2\times\{h\}\), where \(K\) is larger than the critical coupling of the square lattice, and let \(J_e=0\) for all other edges. The law of this deterministic \(J\) satisfies (A1). The planes are independent in the free state. So if \(x\) and \(y\) are in different planes, then \(\bk{\sigma_x\sigma_y}^\free_J=0\), but \(\bk{\sigma_x\sigma_y}^+_J=(\bk{\sigma_0}^+_J)^2>0\).

\emph{Covariance under all translations.} For \(d\ge3\) and homogeneous couplings at low temperature there are Gibbs states with an interface \cite{Do}. They are invariant under the translations in \(d-1\) directions, and they are not mixtures of the plus and the minus state. For random couplings and zero temperature, Bassan, Gilboa and Peled \cite{BGP} proved in dimension \(d\ge4\), for suitable distributions, that there are nonconstant ground states that are covariant under the translations in \(d-1\) directions. So in Theorem~\ref{th:meta} one cannot expect to replace \(\Z^d\) by \(\Z^{d-1}\).

\emph{\textup{(A3)}} is used only to show that a covariant Gibbs state has the energy of the plus state. We do not know whether it can be omitted for dependent couplings.

\subsection{Earlier work and the proof}

For homogeneous ferromagnets Lebowitz \cite{Le} proved that all translation-invariant Gibbs states are mixtures of the plus and the minus state if and only if the energies of the free and the plus state agree, and that this holds except possibly at countably many temperatures. Bodineau \cite{Bo} proved it at all temperatures except the critical one, for finite-range interactions. Raoufi \cite{Ra} gave a proof with random currents at all temperatures, for all transitive amenable graphs. Hansen and Klausen \cite{HK} proved that the infinite cluster of the double random current has one end if the graph has one end. For the sum of a free and a plus current they use the result of Raoufi. Aizenman, Duminil-Copin and Sidoravicius \cite{ADS} had used random currents and the uniqueness of their infinite cluster to prove the continuity of the magnetization at the critical point if the free state has no long-range order. For layered models, whose couplings are invariant in all directions but one, the equality of the free state and the equal mixture was proved in the preprint \cite{Lay}. We use ideas from there, but the proofs below do not depend on it.

For random couplings we found the following. Theorem~2.3 of Wouts \cite{Wo1}, described above, is the analogue of the result of Lebowitz for random-cluster measures. At temperatures with \(m(\beta)=0\) the Gibbs state is unique and the free and wired measures agree, see \cite[Proposition~9]{CS}. In dimension \(d\le2\) a general theorem of Aizenman and Wehr \cite{AW} says that a first-order transition is rounded by independent disorder that couples directly to the order parameter, in our case to the energy. We could not consult that paper. We know the theorem from the versions in \cite[Theorem~1]{GAL}, where the random parameters have a density, and in the thesis of Greenblatt \cite[Proposition~2.3.1]{Gre}. There it is enough at positive temperature that they have a finite moment of an order larger than \(2\) and a distribution without isolated atoms, and for systems with a monotonicity property every nontrivial distribution with such a moment is allowed. Chayes and Shtengel \cite{CS} use the theorem in the form that the energy of the disordered Potts model on the square lattice is continuous at all temperatures, and deduce that there is a unique state with zero magnetization at the self-dual points. Let \(d=2\), and let the nearest-neighbour couplings be independent and identically distributed, with a finite moment of an order larger than \(2\) and without isolated atoms. Then the theorem in the form of \cite{Gre} implies that the averaged energies of the free and the plus state agree, and Theorem~\ref{th:free} follows as in Section~\ref{se:energy}. For the dilute model in \(d=2\) this is probably also true. So we do not claim that Theorems~\ref{th:free}, \ref{th:cont} and~\ref{th:mag} and Corollary~\ref{co:N} are new for \(d=2\). We found no earlier version of Theorem~\ref{th:free} at all temperatures for \(d\ge3\).

The proof of Theorem~\ref{th:free} follows \cite{Ra,Lay}. One assumes that the plus state has a larger energy than the free state at some edge. Then the sum of a plus current and an independent free current has an infinite cluster with two ends which looks like a chain: infinitely many bridges separate its two ends. In such a cluster two vertices that are far apart are not joined by two edge-disjoint paths. On the other hand, the switching lemma shows that two edge-disjoint paths exist with a probability that is bounded below, for pairs of vertices at arbitrary distance. In \cite{Ra,Lay} the constants in the last step come from the invariance of the couplings. For random couplings there is no uniform bound: the weight of a bridge \(e\) in the current is proportional to \(J_e\), which can be large, and the probability that a vertex is in the infinite cluster of the free random-cluster measure depends on \(J\) and can be small. There are two observations that solve this problem. First, the uniqueness of the infinite cluster, the number of its ends and the structure of the bridges are statements on the joint law of the couplings and the currents. This law is translation invariant, and for the argument of Burton and Keane \cite{BK} it is enough that every edge with \(J_e>0\) can be opened with a positive conditional probability, without a uniform bound. The same idea was used by Gandolfi, Keane and Newman \cite{GKN}. Second, the estimates for a pair of distant vertices are needed only for a set of couplings whose probability is bounded below, and by stationarity all constants can be controlled on such a set, uniformly in the distance (Lemma~\ref{le:good}). A finite volume that appears in the argument depends on the couplings and on the distance, but this does no harm. No ergodic theorem along the distance and no mixing property of \(\Prob\) is needed.

Section~\ref{se:prel} contains the preliminaries, among them the uniqueness of the infinite cluster in a random environment that may contain zeros (Proposition~\ref{pr:perc}). Theorem~\ref{th:free} is proved in Section~\ref{se:energy}, Theorems~\ref{th:cont} and~\ref{th:mag} in Section~\ref{se:cont}, and Theorem~\ref{th:meta} in Section~\ref{se:meta}. In Sections~\ref{se:prel} and~\ref{se:energy} the inverse temperature is included in the couplings, that is, \(\beta=1\). This is no restriction, because (A1) and (A2) hold for \(\beta J\) if they hold for \(J\).

\section{Preliminaries}\label{se:prel}

\subsection{The states}

For finite \(\Lambda\subset\Z^d\) let \(E(\Lambda)\) be the set of the edges with both ends in \(\Lambda\), \(\Eb(\Lambda)\) the set of the edges with at least one end in \(\Lambda\), and \(\bd\Lambda=\Eb(\Lambda)\setminus E(\Lambda)\). For given couplings \(J\) let \(\bk\cdot_{\Lambda,J}^\free\) be the Ising measure on \(\Lambda\) with the edges in \(E(\Lambda)\). For \(\eta\in\{\pm1\}^{\Z^d}\) let \(\bk\cdot_{\Lambda,J}^\eta\) be the one with the edges in \(\Eb(\Lambda)\) and with the spins outside \(\Lambda\) equal to those of \(\eta\). The case \(\eta\equiv+1\) is denoted by \(+\). By the inequalities of Griffiths, Kelly and Sherman (GKS) \cite{Gr,KS}, for every finite \(A\)
\begin{equation}\label{eq:gks}
 \bk{\sigma_A}^\free_J=\sup_\Lambda\bk{\sigma_A}^\free_{\Lambda,J},\qquad \bk{\sigma_A}^+_J=\inf_\Lambda\bk{\sigma_A}^+_{\Lambda,J},\qquad 0\le\bk{\sigma_A}^\free_J\le\bk{\sigma_A}^+_J,
\end{equation}
and all these quantities are nondecreasing in every coupling. Here \(\Lambda\) runs over the finite sets that contain \(A\), and the supremum and the infimum are limits as \(\Lambda\uparrow\Z^d\). All this holds for every \(J\), without any invariance. The plus state is the largest Gibbs state in the sense of stochastic domination, so it is an extremal Gibbs state. In the free state \(\bk{\sigma_A}^\free_J=0\) if \(|A|\) is odd. By \eqref{eq:gks} the correlations are measurable functions of \(J\), and \(\bk{\sigma_{A+t}}^\#_{\tau_tJ}=\bk{\sigma_A}^\#_J\).

We write \(B_m=\{x\in\Z^d:|x|\le m\}\). For a graph with vertex set \(\Z^d\) and edges in \(\Ed\), \(x\conn\bd B_m\) means that \(x\in B_m\) is connected inside \(B_m\) to a vertex of \(B_m\) that is an end of an edge in \(\bd B_m\). Let \(\cC_J\) be the vertex set of the infinite cluster of \(\G_J\) if there is one, and \(\cC_J=\emptyset\) otherwise. By (A2) this is well defined for almost every \(J\).

If for every \(J\) we have a probability measure \(P_J\) on some space of configurations on \(\Ed\), which depends measurably on \(J\), then we write \(\bP\) for the joint law of \((J,\xi)\), where \(J\) has the law \(\Prob\) and \(\xi\) has the law \(P_J\) given \(J\). If \(P_{\tau_tJ}\) is the image of \(P_J\) under \(\tau_t\), then \(\bP\) is translation invariant. This is so in all cases below.

\subsection{The random-cluster representation}

Let \(p_e=1-e^{-2J_e}\). For finite \(\Lambda\) let \(\phi^0_{\Lambda,J}\) be the random-cluster measure on \(\{0,1\}^{E(\Lambda)}\) with cluster weight \(2\), so that \(\phi^0_{\Lambda,J}(\omega)\) is proportional to \(2^{\#\text{clusters}}\prod_ep_e^{\omega_e}(1-p_e)^{1-\omega_e}\). Let \(\phi^1_{\Lambda,J}\) be the measure on \(\{0,1\}^{\Eb(\Lambda)}\) defined in the same way after all vertices outside \(\Lambda\) are identified to one vertex. An edge with \(\omega_e=1\) is open. We use the following standard facts \cite{Gri}, which hold for every \(J\). These measures are positively associated. As \(\Lambda\uparrow\Z^d\) they converge weakly to measures \(\phi^0_J\) and \(\phi^1_J\), and for increasing local events \(\phi^0_{\Lambda,J}(A)\uparrow\phi^0_J(A)\) and \(\phi^1_{\Lambda,J}(A)\downarrow\phi^1_J(A)\). So \(\phi^0_J\le\phi^1_J\) stochastically. Given the configuration outside \(\Eb(\Lambda)\), the conditional law under \(\phi^1_J\) on \(\Eb(\Lambda)\) is dominated by \(\phi^1_{\Lambda,J}\). Given the configuration outside \(E(\Lambda)\), the conditional law under \(\phi^0_J\) on \(E(\Lambda)\) dominates \(\phi^0_{\Lambda,J}\). Finally, under \(\phi^0_J\) and \(\phi^1_J\) every edge \(e\) is open with conditional probability at least \(p_e/(2-p_e)=\tanh J_e\), given all other edges, and edges with \(J_e=0\) are closed.

For finite \(A\subset\Z^d\) let \(F_A\) be the event that every cluster contains an even number of points of \(A\), and let \(G_A\) be the event that every finite cluster contains an even number of points of \(A\).

\begin{lemma}\label{le:fk}
For every \(J\):
\begin{enumerate}
\item[\textup{(i)}] \(\bk{\sigma_A}^\free_J=\phi^0_J(F_A)\) if \(|A|\) is even, and \(\bk{\sigma_A}^+_J=\phi^1_J(G_A)\) for all finite \(A\). In particular \(\bk{\sigma_x}^+_J=\phi^1_J(x\conn\infty)\).
\item[\textup{(ii)}] \(\phi^0_J(\omega_e=1)=\frac12p_e(1+\bk{\sigma_e}^\free_J)\) and \(\phi^1_J(\omega_e=1)=\frac12p_e(1+\bk{\sigma_e}^+_J)\) for every edge \(e\).
\item[\textup{(iii)}] \(\phi^1_J\) is trivial on the tail \(\sigma\)-field. In particular the probability under \(\phi^1_J\) that there is an infinite cluster is \(0\) or \(1\).
\end{enumerate}
\end{lemma}
\begin{proof}
We omit \(J\) from the notation. We use the coupling of Edwards and Sokal \cite{ES}: given the spins, every edge \(e=xy\) with \(\sigma_x=\sigma_y\) is opened with probability \(p_e\), and all other edges are closed. In finite volume this gives the random-cluster measures from the Ising measures, and given the clusters the spins are constant on each cluster, with independent uniform signs, except that the cluster of the outer vertex has the sign \(+\).

(i) So \(\bk{\sigma_A}^\free_\Lambda=\phi^0_\Lambda(F_A)\), and \(\bk{\sigma_A}^+_\Lambda\) is the probability under \(\phi^1_\Lambda\) of the event \(G_A^\Lambda\) that every cluster which does not contain the outer vertex contains an even number of points of \(A\). The event \(F_A\) is increasing. Let \(F_A^m\) be the same event for the clusters formed by the open edges in \(E(B_m)\). Then \(F_A^m\uparrow F_A\), since \(A\) is finite. So \(\liminf_\Lambda\phi^0_\Lambda(F_A)\ge\lim_\Lambda\phi^0_\Lambda(F^m_A)=\phi^0(F_A^m)\to\phi^0(F_A)\) as \(m\to\infty\). Since \(\phi_\Lambda^0\), extended by closed edges, is dominated by \(\phi^0\), also \(\phi^0_\Lambda(F_A)\le\phi^0(F_A)\). For the second formula let \(G^m_A\) be the event that every cluster of the open edges in \(\Eb(B_m)\) that contains no vertex outside \(B_m\) contains an even number of points of \(A\). It is increasing and local, and it decreases to \(G_A\) as \(m\to\infty\). For \(\Lambda\supset B_m\) we have \(G_A^\Lambda\subset G_A^m\), so \(\limsup_\Lambda\phi^1_\Lambda(G^\Lambda_A)\le\phi^1(G^m_A)\to\phi^1(G_A)\). On the other hand \(\phi^1_\Lambda(G_A^\Lambda)\ge\phi^1(G_A^\Lambda)\ge\phi^1(G_A)\).

(ii) In finite volume this is clear from the coupling, and we pass to the limit.

(iii) Let \(B\) be a tail event and \(A\) an increasing local event. For large \(\Lambda\), \(\phi^1(A\cap B)\le\phi_\Lambda^1(A)\phi^1(B)\). So \(\phi^1(A\cap B)\le\phi^1(A)\phi^1(B)\). The same holds for the complement of \(B\), and the sum of both inequalities is an equality. So \(\phi^1(A\cap B)=\phi^1(A)\phi^1(B)\) for all increasing local \(A\), and then for all events \(A\), in particular for \(A=B\).
\end{proof}

\subsection{Percolation in a random environment}

\begin{proposition}\label{pr:perc}
Assume \textup{(A1)} and \textup{(A2)}. Let \((J,\omega)\) be random, where \(J\) has the law \(\Prob\) and \(\omega\in\{0,1\}^\Ed\), with a translation-invariant joint law \(\bP\). Suppose that \(\omega_e=0\) if \(J_e=0\), and that for every edge \(e\)
\begin{equation}\label{eq:fe}
 \bP\bigl(\omega_e=1\bigm|J,(\omega_{e'})_{e'\ne e}\bigr)>0\qquad\text{almost surely on }\{J_e>0\}.
\end{equation}
Then \(\bP\)-almost surely the open edges form at most one infinite cluster. If there is one, it has at most two ends: for every finite \(F\subset\Z^d\) the cluster has at most two infinite components after the vertices of \(F\) are removed.
\end{proposition}

This is the argument of Burton and Keane \cite{BK}. Since some edges can never be opened, and since there is no uniform lower bound in \eqref{eq:fe}, we give the details. A cluster is regarded as a connected graph. For \(W\subset\Z^d\) let \(\omega\setminus W\) be the graph of the open edges without the vertices in \(W\) and the edges at these vertices. A set \(K\) of vertices is \emph{adjacent} to \(W\) if an open edge joins a vertex of \(K\) and a vertex of \(W\).

\begin{lemma}\label{le:open}
Let \(E_0\subset\Ed\) be finite, and let \(S=S(J)\subset E_0\) be a measurable function of \(J\) with \(J_e>0\) for all \(e\in S(J)\). Let \(\omega^S\) be the configuration \(\omega\) after all edges in \(S(J)\) are opened.
\begin{enumerate}
\item[\textup{(i)}] If \(\bP((J,\omega^S)\in A)>0\) for an event \(A\), then \(\bP((J,\omega)\in A)>0\).
\item[\textup{(ii)}] If \(I\) is a translation-invariant event, then \(\bP((J,\omega)\in I,\ (J,\omega^S)\notin I)=0\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) There is a fixed set \(\{e_1,\dots,e_k\}\) such that \(A_0=\{(J,\omega^S)\in A,\ S(J)=\{e_1,\dots,e_k\}\}\) has positive probability. Let \(A_i=A_{i-1}\cap\{\omega_{e_i}=1\}\). The event \(A_{i-1}\) does not depend on \(\omega_{e_i}\), and \(J_{e_i}>0\) on it. So by \eqref{eq:fe} \(\bP(A_{i-1})>0\) implies \(\bP(A_i)>0\). On \(A_k\) we have \(\omega=\omega^S\).

(ii) For \(j\ge1\) let \(I_j\) be an event that depends only on \((J_e,\omega_e)\) for finitely many \(e\), with \(\bP(I\triangle I_j)\le2^{-j}\). Since \(I\) and \(\bP\) are invariant, \(\bP(I\triangle\tau_tI_j)\le2^{-j}\) for all \(t\). We choose \(t_j\) such that \(\tau_{t_j}I_j\) does not depend on \((J_e,\omega_e)\) for \(e\in E_0\). Let \(I'\) be the event that infinitely many of the \(\tau_{t_j}I_j\) occur. By the lemma of Borel and Cantelli \(\bP(I\triangle I')=0\), and \(I'\) does not depend on \((\omega_e)_{e\in E_0}\). So up to an event of probability \(0\), \((J,\omega)\in I\) implies \((J,\omega)\in I'\) and hence \((J,\omega^S)\in I'\). By (i) \(\bP((J,\omega^S)\in I'\setminus I)=0\), since \(\bP(I'\setminus I)=0\).
\end{proof}

We call a finite nonempty set \(F\subset\Z^d\) a \emph{trifurcation set} of \(\omega\) if \(F\) is connected by open edges in \(E(F)\) and the cluster that contains \(F\) has at least three infinite components after the vertices of \(F\) are removed.

\begin{lemma}\label{le:tree}
Let \(F_1,\dots,F_q\) be pairwise disjoint trifurcation sets of \(\omega\) with union \(Q\). Then \(\omega\setminus Q\) has at least \(q\) infinite clusters that are adjacent to \(Q\).
\end{lemma}
\begin{proof}
Let \(H\) be the graph whose nodes are \(F_1,\dots,F_q\) and the clusters of \(\omega\setminus Q\) that are adjacent to \(Q\), where two nodes are joined if they are adjacent. This graph is finite, because \(Q\) is finite and every vertex has finitely many neighbours. Two clusters of \(\omega\setminus Q\) are never joined. Let \(I\) be the set of the nodes that are infinite clusters. Fix \(i\), let \(C\) be the cluster of \(\omega\) that contains \(F_i\), and let \(K_1,K_2,K_3\) be three infinite components of \(C\) after the removal of \(F_i\). Let \(K'_s\) be an infinite component of \(K_s\) after the removal of \(Q\). It is a cluster of \(\omega\setminus Q\), and it is adjacent to \(K_s\cap Q\), or to \(F_i\) if \(K_s\cap Q=\emptyset\). So \(K'_s\in I\). In the graph \(H\) a path that avoids the node \(F_i\) corresponds to a path in \(\omega\) that avoids the vertices of \(F_i\), because all nodes are connected sets. So \(K'_1,K'_2,K'_3\) are in different components of \(H\) without the node \(F_i\), and all of them are in the component \(H_i\) of \(H\) that contains \(F_i\).

Let \(T\) be a spanning tree of \(H_i\), and let \(T'\) be the smallest subtree of \(T\) that contains \(I\cap H_i\). At least three components of \(T\) without the node \(F_i\) contain elements of \(I\), so \(F_i\) is in \(T'\) and has degree at least \(3\) there. This holds for every \(F_j\) in \(H_i\). All leaves of \(T'\) are in \(I\), and the number of leaves is \(2\) plus the sum of \(\deg-2\) over the other nodes. So \(H_i\) contains at least as many elements of \(I\) as sets \(F_j\). We sum over the components of \(H\) that contain some \(F_j\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:perc}]
Every infinite cluster of \(\omega\) is a connected subset of \(\G_J\), so its vertices are in \(\cC_J\). For \(\ell<L\) we define a random set \(F=F_{\ell,L}(J)\). If \(\cC_J\cap B_\ell\) is not empty and is contained in one cluster of the graph with vertex set \(B_L\) and the edges \(e\in E(B_L)\) with \(J_e>0\), then \(F\) is the vertex set of this cluster. Otherwise \(F=\emptyset\). By (A2) any two vertices of \(\cC_J\cap B_\ell\) are joined by a finite path in \(\G_J\). So for fixed \(\ell\) the probability that \(\cC_J\cap B_\ell\ne\emptyset\) and \(F_{\ell,L}=\emptyset\) tends to \(0\) as \(L\to\infty\). Let \(S(J)\) be the set of the edges \(e\in E(F)\) with \(J_e>0\). If \(F\ne\emptyset\), then \(F\subset\cC_J\), and \(F\) is connected by open edges in \(E(F)\) in the configuration \(\omega^S\).

\emph{Step 1: at most two infinite clusters, with at most two ends each.} Suppose that this is false. We claim that there is an \(\ell\) such that with positive probability \(\omega\setminus B_\ell\) has three different infinite clusters \(K_1,K_2,K_3\) that are adjacent to \(B_\ell\). If with positive probability there are three infinite clusters, then for some \(\ell\) with positive probability all three meet \(B_\ell\), and each of them contains an infinite component after the removal of \(B_\ell\), which is adjacent to \(B_\ell\). If with positive probability there are an infinite cluster \(C\) and a finite set \(F'\) such that \(C\) has at least three infinite components after the removal of \(F'\), then we take \(\ell\) such that with positive probability this holds with a set \(F'\subset B_\ell\) that meets \(C\). Each of the three components contains an infinite component of \(C\) after the removal of \(B_\ell\), and this is adjacent to \(B_\ell\) because \(C\) is connected and meets \(B_\ell\). This proves the claim.

The sets \(K_i\) and the vertices of \(B_\ell\) to which they are adjacent are in infinite clusters of \(\omega\), so they are in \(\cC_J\). We choose \(L>\ell\) such that with positive probability the \(K_i\) exist and \(F=F_{\ell,L}\ne\emptyset\). Suppose that this occurs. Let \(K'_i\) be an infinite component of \(K_i\) after the removal of \(F\). It is adjacent to \(K_i\cap F\), or, if this set is empty, \(K'_i=K_i\) is adjacent to \(\cC_J\cap B_\ell\subset F\). The cluster of \(\omega\setminus F\) that contains \(K'_i\) is in \(\cC_J\setminus F\), so it has no vertex in \(B_\ell\). So it is contained in \(K_i\), and it is equal to \(K_i'\). Hence \(\omega\setminus F\) has at least three infinite clusters that are adjacent to \(F\). This event does not depend on the state of the edges in \(E(F)\). So it also occurs for \(\omega^S\), and then \(F\) is a trifurcation set of \(\omega^S\). By Lemma~\ref{le:open}(i), \(F_{\ell,L}(J)\) is a trifurcation set of \(\omega\) with a probability \(c_0>0\).

For \(t\in(2L+1)\Z^d\) let \(F_t=t+F_{\ell,L}(\tau_{-t}J)\subset t+B_L\). These sets are pairwise disjoint, and by invariance each of them is a trifurcation set of \(\omega\) with probability \(c_0\). Let \(D=B_M\). If \(M\) is large, then there are at least \(c|D|\) such \(t\) with \(t+B_{L+r}\subset D\), where \(c>0\) does not depend on \(M\). Let \(q\) be the number of these \(t\) for which \(F_t\) is a trifurcation set. By Lemma~\ref{le:tree}, \(q\) is at most the number of the infinite clusters of \(\omega\setminus Q\) that are adjacent to \(Q\), where \(Q\) is the union of these sets. Each of these clusters contains a vertex in \(D\) and is infinite, so it contains a vertex in \(D\) that is an end of an edge in \(\bd D\). There are \(O(M^{d-1})\) such vertices, and different clusters are disjoint. So \(cc_0|D|\le\bE q=O(M^{d-1})\). This is false for large \(M\).

\emph{Step 2: there are not exactly two infinite clusters.} Let \(I\) be the event that there are exactly two infinite clusters, and suppose that \(\bP(I)>0\). We choose \(\ell\) such that with positive probability \(I\) occurs and both infinite clusters meet \(B_\ell\), and then \(L\) such that with positive probability also \(F=F_{\ell,L}\ne\emptyset\). Then both infinite clusters meet \(F\), because \(\cC_J\cap B_\ell\subset F\). So in \(\omega^S\) there is only one infinite cluster. Hence \(\bP((J,\omega)\in I,(J,\omega^S)\notin I)>0\). This contradicts Lemma~\ref{le:open}(ii).
\end{proof}

Proposition~\ref{pr:perc} applies to the joint laws of \(J\) and \(\omega\), where \(\omega\) has the law \(\phi^0_J\) or \(\phi^1_J\) given \(J\), since \(\tanh J_e>0\) if \(J_e>0\). So for \(\Prob\)-almost every \(J\) there is at most one infinite cluster under \(\phi_J^0\) and under \(\phi_J^1\). Let
\[
 \pi_J(x)=\phi_J^0(x\conn\infty).
\]
By Lemma~\ref{le:fk}(i), by uniqueness and by positive association we have for \(\Prob\)-almost every \(J\) and all \(x\ne y\)
\begin{equation}\label{eq:pi}
 \bk{\sigma_x\sigma_y}^\free_J=\phi_J^0(x\conn y)\ \ge\ \phi_J^0(x\conn\infty,\,y\conn\infty)\ \ge\ \pi_J(x)\pi_J(y).
\end{equation}
Since \(\pi_{\tau_tJ}(x+t)=\pi_J(x)\), the event that \(\pi_J(x)>0\) for some \(x\) is translation invariant. By (A1) it has probability \(0\) or \(1\). If \(\pi_J(x)>0\) for some \(x\), then \(x\in\cC_J\), and \(\pi_J(y)>0\) for all \(y\in\cC_J\), because the edges of a path in \(\G_J\) from \(y\) to \(x\) can be opened with positive conditional probability. So
\begin{equation}\label{eq:alt}
 \text{either }\pi_J\equiv0\text{ for }\Prob\text{-almost every }J,\text{ or }\pi_J>0\text{ on }\cC_J\ne\emptyset\text{ for }\Prob\text{-almost every }J.
\end{equation}

\subsection{Random currents}

A current on a finite or infinite set \(E\) of edges is a function \(n:E\to\N=\{0,1,\dots\}\). We regard it as a multigraph in which the edge \(e\) occurs \(n_e\) times, and its clusters are the connected components of this multigraph. If \(E\) is finite let \(w(n)=\prod_{e\in E}J_e^{n_e}/n_e!\), with \(0^0=1\). For finite \(\Lambda\) we consider currents on \(E(\Lambda)\) (free) and on \(\Eb(\Lambda)\) (plus). In the second case all vertices outside \(\Lambda\) are identified to one vertex \(g\). The set of sources \(\bd n\) is the set of the \(x\in\Lambda\) for which \(\sum_{e\ni x}n_e\) is odd. For \(A\subset\Lambda\) with \(|A|\) even we write \(Z^\#_\Lambda(A)=\sum_{\bd n=A}w(n)\), with \(\#=\free\) or \(\#=+\). Then \cite{Ai}
\begin{equation}\label{eq:corr}
 \bk{\sigma_A}^\#_{\Lambda,J}=\frac{Z_\Lambda^\#(A)}{Z_\Lambda^\#(\emptyset)} .
\end{equation}
The switching lemma \cite{GHS,Ai} says that for all functions \(f\ge0\) of the sum of two currents, all \(x\ne y\) in \(\Lambda\) and all \(A\subset\Lambda\) with \(|A|\) even
\begin{equation}\label{eq:switch}
 \sum_{\substack{\bd n_1=A\\ \bd n_2=\{x,y\}}}w(n_1)w(n_2)f(n_1+n_2)=\sum_{\substack{\bd n_1=A\triangle\{x,y\}\\ \bd n_2=\emptyset}}w(n_1)w(n_2)f(n_1+n_2)\,\1\{x\conn y\text{ in }\Lambda\text{ in }n_1+n_2\}.
\end{equation}
Here \(n_1\) is a plus current and \(n_2\) is a free current on \(\Lambda\), and ``in \(\Lambda\)'' means that only edges in \(E(\Lambda)\) are used. Let \(P^\#_{\Lambda,J}\) be the probability measure on sourceless currents with weights \(w(n)/Z_\Lambda^\#(\emptyset)\).

\begin{lemma}\label{le:cur}
For every \(J\):
\begin{enumerate}
\item[\textup{(i)}] As \(\Lambda\uparrow\Z^d\), the measures \(P^\free_{\Lambda,J}\) and \(P^+_{\Lambda,J}\) converge weakly to probability measures \(P_J^\free\) and \(P_J^+\) on the currents on \(\Ed\). They are measurable in \(J\), and \(P^\#_{\tau_tJ}\) is the image of \(P^\#_J\) under \(\tau_t\).
\item[\textup{(ii)}] Let \(P^{\free,+}_J\) be the law of \(n_1+n_2\), where \(n_1\) and \(n_2\) are independent with laws \(P_J^+\) and \(P_J^\free\). Under \(P_J^\free\), \(P_J^+\) and \(P_J^{\free,+}\), every edge \(e\) satisfies \(n_e>0\) with conditional probability at least \(J_e^2/(2+J_e^2)\), given the values of \(n\) on all other edges, and \(n_e=0\) if \(J_e=0\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let \(E\subset E(\Lambda)\), and let \(k\) be a current on \(E\) with sources \(\bd k\). We expand \(\exp(J_e\sigma_e)\) into its power series for all \(e\notin E\). This gives
\begin{equation}\label{eq:local}
 P^\#_{\Lambda,J}(n=k\text{ on }E)=\bk{f_{k,J}}^\#_{\Lambda,J},\qquad f_{k,J}=w(k)\,\sigma_{\bd k}\prod_{e\in E}e^{-J_e\sigma_e}.
\end{equation}
The function \(f_{k,J}\) is local and even under the global spin flip, so the right side converges. We have \(\sum_kf_{k,J}=1\), and the sum converges uniformly in \(\sigma\), so the limits define probability measures. The other statements follow from the corresponding ones for the states.

(ii) The function \(f_{k,J}\) depends on \(k_e\) only through the factor \(J_e^{k_e}/k_e!\) and the parity of \(k_e\). So \(P_J^\#(n_e=2,\ n=k\text{ on }E)=\frac12J_e^2P_J^\#(n_e=0,\ n=k\text{ on }E)\) for finite \(E\not\ni e\). Hence the conditional probability \(q\) of \(n_e=0\) satisfies \(1-q\ge\frac12J_e^2q\), and this is the claim for \(P_J^\free\) and \(P_J^+\). For the sum \(n_1+n_2\) we condition on both currents on all other edges and use the bound for \(n_1\).
\end{proof}

We write \(\bP^\free\), \(\bP^+\) and \(\bP^{\free,+}\) for the joint laws of \((J,n)\), where \(n\) has the law \(P_J^\free\), \(P_J^+\) or \(P_J^{\free,+}\) given \(J\). They are translation invariant. By Lemma~\ref{le:cur}(ii) Proposition~\ref{pr:perc} applies to these laws with \(\omega_e=\1\{n_e>0\}\). So under each of them there is almost surely at most one infinite cluster, and it has at most two ends.

\begin{lemma}\label{le:erg}
Under \textup{(A1)} and \textup{(A2)} the laws \(\bP^+\) and \(\bP^{\free,+}\) are ergodic under the translations \(\tau_t\), \(t\in\Z^d\).
\end{lemma}
\begin{proof}
First we show that for all finite \(A,B\subset\Z^d\) with \(|A|\) and \(|B|\) even and for \(\#\in\{\free,+\}\)
\begin{equation}\label{eq:dec}
 \lim_{|t|\to\infty}\E\Bigl|\bk{\sigma_A\sigma_{B+t}}^\#_J-\bk{\sigma_A}^\#_J\bk{\sigma_{B+t}}^\#_J\Bigr|=0 .
\end{equation}
For the plus state the difference tends to \(0\) for every \(J\), because this state is an extremal Gibbs state \cite[Proposition~7.9]{Ge}. So \eqref{eq:dec} holds by dominated convergence. For the free state we use Lemma~\ref{le:fk}(i). Let \(F_A^m\) be the event from its proof, and let \(F^m_B+t\) be the translate of \(F^m_B\) by \(t\). These events are increasing, and \(F_B^m+t\) depends only on the edges in \(E(B_m+t)\). For fixed \(\Lambda\supset B_m\) and large \(|t|\) the edges in \(E(B_m+t)\) are not in \(E(\Lambda)\). So for the complements of \(F_A^m\) and \(F_B^m+t\), which are decreasing events, positive association and the domination property of \(\phi^0_J\) give
\[
 \phi^0_J(A_1)\phi^0_J(A_2)\le\phi^0_J(A_1\cap A_2)\le\phi^0_{\Lambda,J}(A_1)\phi^0_J(A_2),\qquad A_1=(F_A^m)^c,\ A_2=(F_B^m+t)^c .
\]
We let \(|t|\to\infty\) and then \(\Lambda\uparrow\Z^d\). So for every \(J\) and \(m\) the covariance of \(F_A^m\) and \(F_B^m+t\) under \(\phi_J^0\) tends to \(0\). Moreover \(\E\phi^0_J(F_A\setminus F_A^m)\to0\) as \(m\to\infty\), and by stationarity \(\E\phi^0_J((F_B+t)\setminus(F_B^m+t))=\E\phi^0_J(F_B\setminus F_B^m)\to0\), uniformly in \(t\). So \(\E|\phi^0_J(F_A\cap(F_B+t))-\phi^0_J(F_A)\phi_J^0(F_B+t)|\to0\). Clearly \(F_A\cap(F_B+t)\subset F_{A\cup(B+t)}\) if \(A\) and \(B+t\) are disjoint. Suppose that \(F_{A\cup(B+t)}\) occurs and \(F_A\cap(F_B+t)\) does not. Then there are clusters that contain an odd number of points of \(A\) and an odd number of points of \(B+t\). Since \(|A|\) is even, there are at least two of them, and for almost every \(J\) at least one of them is finite, by uniqueness. For every \(J\) the probability under \(\phi_J^0\) that a finite cluster meets both \(A\) and \(B+t\) tends to \(0\) as \(|t|\to\infty\). This proves \eqref{eq:dec} for the free state.

Now let \(\bQ\) be the joint law of \((J,n_1,n_2)\), where \(n_1\) and \(n_2\) are independent with laws \(P_J^+\) and \(P_J^\free\) given \(J\). We show that \(\bQ\) is ergodic. This is enough, since \(\bP^+\) and \(\bP^{\free,+}\) are images of \(\bQ\) under maps that commute with translations. Let \(I\) be a translation-invariant event and \(\varepsilon>0\). There are a finite set \(E\subset\Ed\), a \(K<\infty\) and an event \(I'\) that depends only on the restriction of \((J,n_1,n_2)\) to \(E\), such that \(J_e,n_{1,e},n_{2,e}\le K\) for all \(e\in E\) on \(I'\), and \(\bQ(I\triangle I')\le\varepsilon\). Then \(|\bQ(I)-\bQ(I'\cap\tau_tI')|\le2\varepsilon\) for all \(t\). Let \(v(J)\) be the conditional probability of \(I'\) given \(J\). We claim that
\begin{equation}\label{eq:vv}
 \lim_{|t|\to\infty}\bigl|\bQ(I'\cap\tau_tI')-\E[v(J)v(\tau_{-t}J)]\bigr|=0 .
\end{equation}
For given \(J\) the event \(I'\) is a finite union of events \(\{n_1=k_1,n_2=k_2\text{ on }E\}\) with \(k_1,k_2\le K\), and it is empty unless \(J\le K\) on \(E\). The same holds for \(\tau_tI'\) with \(E+t\). By \eqref{eq:local} in infinite volume, if \(E\) and \(E+t\) are disjoint, the conditional probability of \(I'\cap\tau_tI'\) is a finite sum of products of two terms of the form
\[
 \bk{f_{k,J}\cdot f_{k',J}}_J^\#,\qquad k\text{ a current on }E,\ k'\text{ a current on }E+t,
\]
with \(\#=+\) for the first and \(\#=\free\) for the second factor, and \(v(J)v(\tau_{-t}J)\) is the same sum with \(\bk{f_{k,J}}_J^\#\bk{f_{k',J}}_J^\#\) instead. The number of summands is bounded by a constant that depends only on \(E\) and \(K\). If \(J\le K\) on \(E\cup(E+t)\), then \(f_{k,J}\) and \(f_{k',J}\) are linear combinations of the functions \(\sigma_A\), where \(A\) is a set of ends of edges in \(E\) or in \(E+t\) and \(|A|\) is even, with coefficients that are bounded by such a constant. So \eqref{eq:vv} follows from \eqref{eq:dec}.

By the mean ergodic theorem and (A1) the average of \(\E[v(J)v(\tau_{-t}J)]\) over \(t\in\Lambda_L\) tends to \((\E v)^2=\bQ(I')^2\) as \(L\to\infty\). So \(|\bQ(I)-\bQ(I')^2|\le2\varepsilon\), and \(|\bQ(I)-\bQ(I)^2|\le4\varepsilon\). Since \(\varepsilon\) is arbitrary, \(\bQ(I)\in\{0,1\}\).
\end{proof}

\section{The free state}\label{se:energy}

In this section we assume (A1) and (A2) and prove the following proposition.

\begin{proposition}\label{pr:edges}
For \(\Prob\)-almost every \(J\), \(\bk{\sigma_e}_J^\free=\bk{\sigma_e}_J^+\) for every edge \(e\) with \(J_e>0\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{th:free} from Proposition~\ref{pr:edges}]
For \(\Prob\)-almost every \(J\) the following holds. Lemma~\ref{le:fk}(ii) and Proposition~\ref{pr:edges} give \(\phi_J^0(\omega_e=1)=\phi_J^1(\omega_e=1)\) for all edges, since \(p_e=0\) if \(J_e=0\). Since \(\phi_J^0\le\phi^1_J\), there is a coupling of the two measures with \(\omega\le\omega'\), and equality of the one-edge probabilities gives \(\omega=\omega'\) almost surely. So \(\phi_J^0=\phi_J^1\). Let \(|A|\) be even. There is at most one infinite cluster under this measure. So if every finite cluster contains an even number of points of \(A\), then so does every cluster. Hence \(F_A\) and \(G_A\) agree up to an event of probability \(0\), and \(\bk{\sigma_A}_J^\free=\bk{\sigma_A}_J^+\) by Lemma~\ref{le:fk}(i). For \(|A|\) even \(\bk{\sigma_A}_J^+=\bk{\sigma_A}_J^-\), and for \(|A|\) odd \(\bk{\sigma_A}^\free_J=0\) and \(\bk{\sigma_A}_J^-=-\bk{\sigma_A}_J^+\). So \(\bk\cdot_J^\free=\frac12(\bk\cdot^+_J+\bk\cdot^-_J)\).
\end{proof}

Until the end of the section we assume that Proposition~\ref{pr:edges} is false. Then there is an edge \(e\) such that
\begin{equation}\label{eq:contra}
 \Prob\bigl(J_e>0,\ \bk{\sigma_e}^+_J>\bk{\sigma_e}^\free_J\bigr)>0 .
\end{equation}

\subsection{Bridges}

For a current \(n\) on \(\Ed\) let \(U(n)\) be the set of the edges \(e=xy\) with \(n_e=1\) such that, after \(n_e\) is changed to \(0\), \(x\) and \(y\) are in different infinite clusters. We call the elements of \(U(n)\) \emph{bridges}. If \(e\) is a bridge and \(C\) is its cluster, then \(C-e\), the graph \(C\) without the edge \(e\), has two components, which are infinite and are called the sides of \(e\).

\begin{lemma}\label{le:exist}
For every \(J\) and every edge \(e\) the probabilities \(P_J^+(e\in U)\) and \(P_J^{\free,+}(e\in U)\) are at least \(J_e(\bk{\sigma_e}_J^+-\bk{\sigma_e}_J^\free)\).
\end{lemma}
\begin{proof}
We may assume \(J_e>0\). Let \(e=xy\) and \(\Lambda\ni x,y\). By \eqref{eq:corr}, and by \eqref{eq:switch} with \(A=\emptyset\) and \(f=1\),
\[
 \bk{\sigma_e}^+_{\Lambda,J}-\bk{\sigma_e}^\free_{\Lambda,J}=\frac1{Z^+_\Lambda(\emptyset)Z^\free_\Lambda(\emptyset)}\sum_{\substack{\bd n_1=\{x,y\}\\ \bd n_2=\emptyset}}w(n_1)w(n_2)\,\1\{x\nconn y\text{ in }\Lambda\text{ in }n_1+n_2\}.
\]
Consider a pair \((n_1,n_2)\) that contributes to the sum. Then \(n_{1,e}=n_{2,e}=0\). The only vertices in \(\Lambda\) with an odd number of edges in \(n_1\) are \(x\) and \(y\), so they are in the same cluster of \(n_1\) if \(g\) is included. Since they are not connected in \(\Lambda\), every path between them passes through \(g\). So \(x\) and \(y\) are both connected to \(g\) in \(n_1\), by paths that use only edges in \(\Eb(\Lambda)\) and reach \(g\) with their last step. Let \(n_1'\) be the current \(n_1\) with \(n_{1,e}'=1\). Then \(\bd n_1'=\emptyset\) and \(w(n_1')=J_ew(n_1)\). So
\begin{equation}\label{eq:Afin}
 (P_{\Lambda,J}^+\otimes P_{\Lambda,J}^\free)(n_1+n_2\in A^\Lambda)\ \ge\ J_e\bigl(\bk{\sigma_e}^+_{\Lambda,J}-\bk{\sigma_e}^\free_{\Lambda,J}\bigr),
\end{equation}
where \(A^\Lambda\) is the event that \(n_e=1\) and that, after \(n_e\) is changed to \(0\), \(x\) and \(y\) are connected to \(g\) and are not connected to each other in \(\Lambda\). For \(B_m\subset\Lambda\) with \(x,y\in B_m\) let \(A^m\) be the event that \(n_e=1\) and that, after \(n_e\) is changed to \(0\), \(x\conn\bd B_m\), \(y\conn\bd B_m\) and \(x\nconn y\) in \(B_m\). Then \(A^\Lambda\subset A^m\), and \(A^m\) is local. We let \(\Lambda\uparrow\Z^d\) in \eqref{eq:Afin} and then \(m\to\infty\). Since \(A^m\) decreases to \(\{e\in U\}\), we get the claim for \(P_J^{\free,+}\).

For \(P_J^+\) we note that if \(x\nconn y\) in \(\Lambda\) in \(n_1+n_2\), then also in \(n_1\). So the difference above is at most \(Z_\Lambda^+(\emptyset)^{-1}\sum_{\bd n_1=\{x,y\}}w(n_1)\1\{x\nconn y\text{ in }\Lambda\text{ in }n_1\}\), and we continue in the same way with \(n_1\) alone.
\end{proof}

For a current \(n\) and \(x\ne y\) let \(\Fl(x,y,n)\) be the maximal number of edge-disjoint paths from \(x\) to \(y\) in the multigraph \(n\), and let \(\Fl(x,\infty,n)\) be the maximal number of edge-disjoint infinite self-avoiding paths that start at \(x\).

\begin{lemma}\label{le:bridges}
Let \(\bP\) be \(\bP^+\) or \(\bP^{\free,+}\). Then \(\bP\)-almost surely \(U(n)\ne\emptyset\), every infinite self-avoiding path in \(n\) contains an element of \(U(n)\), and for every \(x\in\Z^d\)
\begin{enumerate}
\item[\textup{(i)}] \(\Fl(x,y,n)\ge2\) for only finitely many \(y\),
\item[\textup{(ii)}] \(\Fl(x,\infty,n)\le2\).
\end{enumerate}
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95]
 \draw[ink,line width=0.9pt] (-0.9,0) .. controls (-0.5,0.35) .. (0,0.1);
 \draw[ink,line width=0.9pt,dashed] (-1.7,0)--(-0.9,0);
 \foreach \x in {0.7,3.2,5.7,8.2}{
   \draw[ink,line width=0.9pt,fill=ink!8] (\x,0.1) ellipse (0.72 and 0.5);
   \draw[ink,line width=0.7pt] (\x-0.4,0.1) .. controls (\x-0.1,0.5) and (\x+0.1,-0.2) .. (\x+0.4,0.15);
 }
 \foreach \x in {1.42,3.92,6.42}{ \draw[minusc,line width=1.7pt] (\x,0.1)--(\x+1.06,0.1); }
 \draw[ink,line width=0.9pt] (8.9,0.1) .. controls (9.3,-0.2) .. (9.8,0);
 \draw[ink,line width=0.9pt,dashed] (9.8,0)--(10.6,0);
 \fill (2.48,0.1) circle (1.7pt); \node[below] at (2.5,0.02) {\small\(x\)};
 \fill (1.42,0.1) circle (1.7pt); \node[below] at (1.42,0.02) {\small\(x'\)};
 \fill (6.42,0.1) circle (1.7pt); \node[below] at (6.44,0.02) {\small\(y\)};
 \fill (7.48,0.1) circle (1.7pt); \node[below] at (7.5,0.02) {\small\(y'\)};
\end{tikzpicture}
\caption{The infinite cluster under the assumption \eqref{eq:contra}. It has two ends, and infinitely many bridges (red) separate them. The part between two bridges \(xx'\) and \(yy'\) is finite. The proof ends with a contradiction to this picture.}
\label{fi:chain}
\end{figure}

\begin{proof}
By \eqref{eq:contra} and Lemma~\ref{le:exist} \(\bP(U(n)\ne\emptyset)>0\). This event is translation invariant, so by Lemma~\ref{le:erg} its probability is \(1\). By Proposition~\ref{pr:perc} we may assume that there is exactly one infinite cluster \(C\), and that it has at most two ends. Then if finitely many edges are removed from \(C\), at most two infinite components remain. Indeed, an infinite component still has an infinite component after the ends of these edges are removed, since all degrees are finite.

Let \(S(n)\) be the set of the \(e\in U(n)\) such that all other elements of \(U(n)\) are in the same side of \(e\). We claim that \(|S(n)|\le2\). Suppose that \(e_1,e_2,e_3\in S(n)\) are different, and let \(W_i\) be a side of \(e_i\) that does not contain the other two bridges. Then \(W_i\) is an infinite component of \(C-\{e_1,e_2,e_3\}\). The only one of the three bridges with an end in \(W_i\) is \(e_i\), so \(W_1,W_2,W_3\) are different. This is a contradiction.

Since \(\bP\) is translation invariant, \(\bP(e+t\in S)\) does not depend on \(t\), and \(\sum_t\bP(e+t\in S)\le\bE|S|\le2\). So \(\bP(e\in S)=0\) for every edge \(e\), and \(S(n)=\emptyset\) almost surely.

Now suppose that \(n\) contains an infinite self-avoiding path \(R\) without elements of \(U(n)\), and that \(U(n)\ne\emptyset\). We show that \(S(n)\ne\emptyset\). The path \(R\) is contained in \(C\). For \(e\in U(n)\) the path \(R\) is contained in one side of \(e\). Let \(W(e)\) be the other side. Let \(e,e'\in U(n)\) be different. Then \(C-\{e,e'\}\) has three components: a side of \(e\) that does not contain \(e'\), a side of \(e'\) that does not contain \(e\), and a middle component, which contains one end of \(e\) and one end of \(e'\). The first two are infinite, so the middle component is finite and does not contain \(R\). If \(R\) is in the first one, then \(e'\) is in \(W(e)\), \(e\) is not in \(W(e')\), and \(W(e')\subsetneq W(e)\). In this case we write \(e\prec e'\). In the other case \(e'\prec e\). So \(\prec\) is a total order on \(U(n)\), with \(e\prec e'\) if and only if \(W(e')\subsetneq W(e)\). Fix \(e_0\in U(n)\) and a finite path \(\gamma\) in \(C\) from a vertex of \(R\) to an end of \(e_0\) in \(W(e_0)\). If \(e\prec e_0\), then \(W(e_0)\subset W(e)\), so \(\gamma\) contains \(e\). Hence \(e_0\) has only finitely many predecessors, and there is a smallest element \(e_*\) of \(U(n)\). All other elements of \(U(n)\) are in \(W(e_*)\), so \(e_*\in S(n)\). Since \(S(n)=\emptyset\) almost surely, such a path \(R\) almost surely does not exist.

(i) Suppose that \(\Fl(x,y,n)\ge2\). A self-avoiding path from \(x\) to \(y\) contains no bridge, since if it contains \(e\in U(n)\), then \(x\) and \(y\) are in different sides of \(e\), every path from \(x\) to \(y\) uses \(e\), and \(\Fl(x,y,n)\le1\) because \(n_e=1\). So \(y\) is in the cluster of \(x\) in the graph that we get from \(n\) by removing all bridges. Almost surely this graph contains no infinite self-avoiding path, so its clusters are finite.

(ii) Suppose that there are three edge-disjoint infinite self-avoiding paths \(R_1,R_2,R_3\) from \(x\). Almost surely every \(R_i\) contains a bridge \(e_i\). Since \(n_{e_i}=1\), \(e_1,e_2,e_3\) are different and \(R_j\) does not contain \(e_i\) for \(j\ne i\). Let \(W_i\) be the side of \(e_i\) that does not contain \(x\). For \(j\ne i\) the path \(R_j\) starts at \(x\) and does not use \(e_i\), so it does not meet \(W_i\), and \(e_j\) is not in \(W_i\). As above, \(W_1,W_2,W_3\) are different infinite components of \(C-\{e_1,e_2,e_3\}\), a contradiction.
\end{proof}

\subsection{Pairs of distant vertices}

We now assume, in addition to \eqref{eq:contra}, that \(\pi_J>0\) on \(\cC_J\) for \(\Prob\)-almost every \(J\). This is the second alternative in \eqref{eq:alt}. For edges \(e=xx'\) and \(e'=yy'\) let \(D(x,x',y,y')\) be the event that \(e,e'\in U(n)\), and that the finite component of \(C-\{e,e'\}\) contains \(x\) and \(y\) (Figure~\ref{fi:chain}).

\begin{lemma}\label{le:good}
There are \(R<\infty\), \(K<\infty\), \(c>0\) and \(p>0\) with the following property. For every \(t\in\Z^d\) with \(|t|>2R\) there are edges \(xx'\in E(B_R)\) and \(yy'\in E(B_R+t)\), which depend on \(t\) but not on \(J\), such that with \(\Prob\)-probability at least \(c/2\)
\begin{equation}\label{eq:good}
 P_J^+\bigl(D(x,x',y,y')\bigr)\ge c,\qquad 0<J_{xx'}\le K,\quad 0<J_{yy'}\le K,\qquad \pi_J(x)\ge p,\quad\pi_J(y)\ge p .
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{le:bridges} there is an \(R\) with \(\bP^+(U\cap E(B_R)\ne\emptyset)\ge\frac34\). Let \(|t|>2R\). Then \(B_R\) and \(B_R+t\) are disjoint. By invariance \(U\) contains an edge \(e\in E(B_R)\) and an edge \(e'\in E(B_R+t)\) with probability at least \(\frac12\). In this case, as we saw in the proof of Lemma~\ref{le:bridges}, \(C-\{e,e'\}\) has two infinite components and a finite middle component, which contains one end of \(e\) and one end of \(e'\). There are at most \(4|E(B_R)|^2\) choices of \(e\), \(e'\) and of these ends. So with \(c=1/(16|E(B_R)|^2)\) there is a choice of \(x,x',y,y'\) for which \(\bP^+(D(x,x',y,y'))\ge2c\). Since \(\bP^+(D)=\E P_J^+(D)\le c+\Prob(P_J^+(D)\ge c)\), the first inequality in \eqref{eq:good} holds with probability at least \(c\).

Let \(K\) be such that \(\Prob(J_f>K\text{ for some }f\in E(B_R))\le c/8\), and let \(p>0\) be such that \(\Prob(\pi_J(v)<p\text{ for some }v\in\cC_J\cap B_R)\le c/8\). Such \(K\) and \(p\) exist, because \(B_R\) is finite, \(J_f<\infty\), and \(\pi_J>0\) on \(\cC_J\) almost surely. They do not depend on \(t\). By stationarity the same bounds hold for \(B_R+t\). So with probability at least \(c-4c/8=c/2\) the first inequality in \eqref{eq:good} holds and none of these four events occurs. Then \(P_J^+(D)>0\). So \(J_{xx'}\) and \(J_{yy'}\) are positive, and \(x\) and \(y\) are in \(\cC_J\), because on \(D\) they are in an infinite cluster of \(n\). This gives the other inequalities.
\end{proof}

\begin{lemma}\label{le:plus}
Suppose that \(J\), \(xx'\) and \(yy'\) are as in \eqref{eq:good}, with \(|t|>2R\). Then there is an \(m\) such that for all sufficiently large \(\Lambda\)
\begin{equation}\label{eq:plus}
 \sum_{\bd n=\{x,y\}}w(n)\,\1\{x\conn y\text{ in }B_m\}\ \ge\ \frac c{2K^2}\,Z_\Lambda^+(\emptyset),
\end{equation}
where the sum is over the currents on \(\Eb(\Lambda)\). The number \(m\) may depend on \(J\) and \(t\).
\end{lemma}
\begin{proof}
Let \(e=xx'\) and \(e'=yy'\). The vertices \(x,x',y,y'\) are different, because \(B_R\) and \(B_R+t\) are disjoint. For \(m\) with \(x,x',y,y'\in B_m\) let \(D_m\) be the event that \(n_e=n_{e'}=1\), and that after \(n_e\) and \(n_{e'}\) are changed to \(0\) the cluster of \(x\) is contained in \(B_{m-r}\) and contains \(y\), but neither \(x'\) nor \(y'\). This event depends only on \(n\) in \(E(B_m)\), because every edge with an end in \(B_{m-r}\) is in \(E(B_m)\). It is increasing in \(m\), and \(D(x,x',y,y')\) is contained in the union of the \(D_m\). So there is an \(m\) with \(P_J^+(D_m)>\frac c2\), and then \(P_{\Lambda,J}^+(D_m)\ge\frac c2\) for all large \(\Lambda\).

Let \(n'\) be the current \(n\) with \(n_e\) and \(n_{e'}\) changed from \(1\) to \(0\). If \(\bd n=\emptyset\), then \(\bd n'=\{x,x',y,y'\}\), and \(w(n)=J_eJ_{e'}w(n')\). For a current \(n'\) let \(\mathcal K\) be the cluster of \(x\), and let \(D'_m\) be the event that \(\mathcal K\) is contained in \(B_{m-r}\) and contains \(y\), but neither \(x'\) nor \(y'\). We get
\begin{equation}\label{eq:four}
 \sum_{\bd n'=\{x,x',y,y'\}}w(n')\1_{D'_m}(n')\ \ge\ \frac{c}{2J_eJ_{e'}}\,Z_\Lambda^+(\emptyset)\ \ge\ \frac c{2K^2}\,Z_\Lambda^+(\emptyset).
\end{equation}
We fix the vertex set \(W\) of \(\mathcal K\) and the values of \(n'\) on \(E(W)\). On \(D'_m\) we have \(x,y\in W\), \(x',y'\notin W\) and \(g\notin W\). The current \(n'\) vanishes on the edges between \(W\) and its complement, and the rest is a current \(n''\) on the edges of \(\Eb(\Lambda)\) with no end in \(W\). Its sources are \(\{x',y'\}\), and the sources of the first part are \(\{x,y\}\). By \eqref{eq:corr} for the graph without \(W\) the sum of \(w(n'')\) over the currents with sources \(\{x',y'\}\) is a correlation, which is at most \(1\), times the sum over the sourceless ones. So the left side of \eqref{eq:four} does not decrease if we replace \(\bd n'=\{x,x',y,y'\}\) by \(\bd n'=\{x,y\}\). Since \(D'_m\) implies \(x\conn y\) in \(B_m\), this proves \eqref{eq:plus}.
\end{proof}

\begin{lemma}\label{le:freepair}
Let \(J\) be such that \(P^\free_J\)-almost surely there is no infinite cluster. Let \(x\ne y\) be vertices of the same cluster of \(\G_J\), and let \(a=\bk{\sigma_x\sigma_y}_J^\free>0\). Then there is an \(m\) such that for all sufficiently large \(\Lambda\)
\begin{equation}\label{eq:free2}
 \sum_{\bd n=\{x,y\}}w(n)\,\1\{x\conn y\text{ in }B_m\}\ \ge\ \frac a2\,Z^\free_\Lambda(\emptyset),
\end{equation}
where the sum is over the currents on \(E(\Lambda)\).
\end{lemma}
\begin{proof}
If \(\bd n=\{x,y\}\), then \(x\conn y\), and either \(x\conn y\) in \(B_m\) or \(x\conn\bd B_m\). By \eqref{eq:corr} the sum of \(w(n)\) over all \(n\) with \(\bd n=\{x,y\}\) is \(\bk{\sigma_x\sigma_y}^\free_{\Lambda,J}Z_\Lambda^\free(\emptyset)\), and this is at least \(\frac34aZ_\Lambda^\free(\emptyset)\) for large \(\Lambda\). We show that
\begin{equation}\label{eq:K}
 \sum_{\bd n=\{x,y\}}w(n)\1\{x\conn\bd B_m\}\le M\sum_{\bd n=\emptyset}w(n)\1\{x\conn\bd B_m\}
\end{equation}
with a constant \(M\) that depends on \(J\), \(x\) and \(y\), but not on \(m\) and \(\Lambda\), if \(m\) is large. The right side is \(M\,P^\free_{\Lambda,J}(x\conn\bd B_m)Z^\free_\Lambda(\emptyset)\). As \(\Lambda\uparrow\Z^d\) the probability tends to \(P_J^\free(x\conn\bd B_m)\), and this tends to \(P_J^\free(x\conn\infty)=0\) as \(m\to\infty\). So we can choose \(m\) such that the right side of \eqref{eq:K} is at most \(\frac14aZ_\Lambda^\free(\emptyset)\) for all large \(\Lambda\), and \eqref{eq:free2} follows.

To prove \eqref{eq:K} we fix a self-avoiding path \(\gamma\) from \(x\) to \(y\) in \(\G_J\), and we take \(m\) so large that \(\gamma\) is in \(B_m\). For a current \(n\) let \(\hat n\) be its restriction to the edges that are not in \(\gamma\), and let \(\1_F(\hat n)\) be the indicator of the event that \(x\conn\bd B_m\) if all edges of \(\gamma\) are added to \(\hat n\). Then \(\1\{x\conn\bd B_m\}\le\1_F(\hat n)\), with equality if \(n>0\) on \(\gamma\). For given \(\hat n\) there is exactly one choice of the parities of \(n\) on \(\gamma\) for which \(\bd n=\{x,y\}\), if there is any, and the opposite parities on all edges of \(\gamma\) give \(\bd n=\emptyset\). For an edge \(f\) of \(\gamma\) the sum of \(J_f^j/j!\) is \(\cosh J_f\) over the even \(j\), \(\sinh J_f\) over the odd \(j\), and \(\cosh J_f-1\) over the even \(j\ge2\). So \eqref{eq:K} holds with
\[
 M=\prod_{f\in\gamma}\max\Bigl(\frac{\cosh J_f}{\sinh J_f},\ \frac{\sinh J_f}{\cosh J_f-1}\Bigr),
\]
if on the right side we keep only the currents with \(n>0\) on \(\gamma\). This is finite, since \(J_f>0\) on \(\gamma\).
\end{proof}

\subsection{Proof of Proposition~\ref{pr:edges}}

We derive a contradiction from \eqref{eq:contra}. There are three cases. They cover all possibilities, by \eqref{eq:alt} and because the event that \(P_J^\free\) has an infinite cluster with positive probability is a translation-invariant event for \(J\), which has probability \(0\) or \(1\) by (A1).

\emph{Case 1: \(\pi_J\equiv0\) for \(\Prob\)-almost every \(J\).} By \eqref{eq:switch} with \(A=\{x,y\}\) and \(f=1\), and by \eqref{eq:corr}, the probability of \(x\conn y\) in \(\Lambda\) under \(P_{\Lambda,J}^+\otimes P^\free_{\Lambda,J}\) is \(\bk{\sigma_x\sigma_y}^+_{\Lambda,J}\bk{\sigma_x\sigma_y}_{\Lambda,J}^\free\). We apply this to the local events \(x\conn y\) in \(B_m\), let \(\Lambda\uparrow\Z^d\) and then \(m\to\infty\), and get
\[
 P_J^{\free,+}(x\conn y)\le\bk{\sigma_x\sigma_y}_J^\free=\phi_J^0(x\conn y).
\]
For almost every \(J\) the cluster of \(x\) is finite \(\phi_J^0\)-almost surely, so the right side tends to \(0\) as \(y\to\infty\). By dominated convergence, for every \(R\)
\[
 \bP^{\free,+}\bigl(x\conn y\text{ for some }x\in B_R,\,y\in B_R+t\bigr)\ \le\ \sum_{x,z\in B_R}\E\phi_J^0(x\conn z+t)\ \longrightarrow\ 0\qquad(|t|\to\infty).
\]
By Lemma~\ref{le:bridges} there is an infinite cluster \(\bP^{\free,+}\)-almost surely, and it is unique. We choose \(R\) such that it meets \(B_R\) with probability at least \(\frac34\). Then with probability at least \(\frac12\) it meets \(B_R\) and \(B_R+t\), for every \(t\). This is a contradiction.

\emph{Case 2: for \(\Prob\)-almost every \(J\) there is an infinite cluster with positive probability under \(P_J^\free\).} By Lemma~\ref{le:cur}(ii) the edges of a finite path in \(\G_J\) can be opened with positive conditional probability. So \(P_J^\free(x\conn\infty)>0\) for almost every \(J\) and all \(x\in\cC_J\). Let \(e=xy\) satisfy \eqref{eq:contra}. For \(J\) in the event in \eqref{eq:contra} we have \(P_J^+(e\in U)>0\) by Lemma~\ref{le:exist}, and in particular \(x\in\cC_J\). If \(e\in U(n_1)\), then \(\Fl(x,\infty,n_1)\ge2\), because one infinite self-avoiding path from \(x\) stays in the side of \(e\) that contains \(x\), and another one starts with \(e\) and stays in the other side after that. If also \(x\conn\infty\) in \(n_2\), then \(\Fl(x,\infty,n_1+n_2)\ge3\). So for these \(J\)
\[
 P_J^{\free,+}\bigl(\Fl(x,\infty,n)\ge3\bigr)\ge P_J^+(e\in U)\,P_J^\free(x\conn\infty)>0 .
\]
Since the event in \eqref{eq:contra} has positive probability, \(\bP^{\free,+}(\Fl(x,\infty,n)\ge3)>0\). This contradicts Lemma~\ref{le:bridges}(ii).

\emph{Case 3: for \(\Prob\)-almost every \(J\), \(\pi_J>0\) on \(\cC_J\), and there is no infinite cluster \(P_J^\free\)-almost surely.} Let \(R,K,c,p\) be as in Lemma~\ref{le:good}. Let \(|t|>2R\), let \(xx'\) and \(yy'\) be the edges from this lemma, and let \(J\) be such that \eqref{eq:good} holds. We exclude a set of \(J\) of probability \(0\). By \eqref{eq:pi} \(\bk{\sigma_x\sigma_y}^\free_J\ge p^2\). We choose \(m\) so large that \eqref{eq:plus}, and \eqref{eq:free2} with \(a\ge p^2\), hold for all large \(\Lambda\). This is possible, since the left sides of both inequalities are nondecreasing in \(m\). The number \(m\) depends on \(J\) and \(t\), but \(R,K,c,p\) do not. We multiply the two inequalities. If \(x\conn y\) in \(B_m\) in \(n_1\) and in \(n_2\), then there are two edge-disjoint paths from \(x\) to \(y\) in \(B_m\) in \(n_1+n_2\). Let \(\Fl_m\) be the maximal number of edge-disjoint paths in \(B_m\). By \eqref{eq:switch} with \(A=\{x,y\}\) and \(f=\1\{\Fl_m(x,y,\cdot)\ge2\}\) we get
\[
 (P_{\Lambda,J}^+\otimes P_{\Lambda,J}^\free)\bigl(\Fl_m(x,y,n_1+n_2)\ge2\bigr)\ \ge\ \frac c{2K^2}\cdot\frac{p^2}2 .
\]
The event is local. So \(P_J^{\free,+}(\Fl(x,y,n)\ge2)\ge cp^2/(4K^2)\), with a bound that does not depend on \(J\) and \(t\). Since \eqref{eq:good} holds with probability at least \(c/2\),
\[
 \bP^{\free,+}\bigl(\Fl(x,y,n)\ge2\text{ for some }x\in B_R\text{ and }y\in B_R+t\bigr)\ \ge\ \frac{c^2p^2}{8K^2}\qquad\text{for all }|t|>2R .
\]
By Lemma~\ref{le:bridges}(i) there are almost surely only finitely many \(y\) with \(\Fl(x,y,n)\ge2\) for some \(x\in B_R\). So the left side tends to \(0\) as \(|t|\to\infty\). This is a contradiction, and Proposition~\ref{pr:edges} is proved.\qed

Corollary~\ref{co:N} follows from Theorem~\ref{th:free}, because \(\lim_\Lambda\E\phi^i_{\Lambda,\beta J}=\E\phi^i_{\beta J}\) for \(i\in\{0,1\}\), by dominated convergence.

\section{Continuity}\label{se:cont}

\begin{proof}[Proof of Theorem~\ref{th:cont}]
(i) For fixed \(J\) the functions \(\beta'\mapsto\bk{\sigma_A}^\#_{\Lambda,\beta'J}\) are continuous and nondecreasing. So by \eqref{eq:gks} \(\bk{\sigma_A}^\free_{\beta'J}\) is left-continuous and \(\bk{\sigma_A}^+_{\beta'J}\) is right-continuous in \(\beta'\). Suppose that \(\bk{\sigma_A}^\free_{\beta J}=\bk{\sigma_A}^+_{\beta J}\). If \(\beta'\uparrow\beta\), then \(\bk{\sigma_A}^\free_{\beta'J}\le\bk{\sigma_A}^+_{\beta'J}\le\bk{\sigma_A}^+_{\beta J}\), and the first expression tends to \(\bk{\sigma_A}^\free_{\beta J}=\bk{\sigma_A}^+_{\beta J}\). If \(\beta'\downarrow\beta\), then \(\bk{\sigma_A}^\free_{\beta J}\le\bk{\sigma_A}^\free_{\beta'J}\le\bk{\sigma_A}^+_{\beta'J}\), and the last expression tends to \(\bk{\sigma_A}^+_{\beta J}\). So both functions are continuous at \(\beta\). By Theorem~\ref{th:free} this holds for almost every \(J\) and all \(A\) with \(|A|\) even. The statement on the averages follows by dominated convergence.

(ii) The two expressions for \(u\) agree by Theorem~\ref{th:free}, and \(u\) is continuous by (i) and dominated convergence. For every integrable function \(h\) of \(J\) the ergodic theorem says that \(L^{-d}\sum_{x\in\Lambda_L}h(\tau_{-x}J)\to\E h\) almost surely. Let \(k\ge r\), and let \(\Lambda_L^k\) be the set of the \(x\in\Lambda_L\) with \(B_k+x\subset\Lambda_L\). This is a translate of a cube with side \(L-2k\) by a fixed vector, so the same limit holds for the sums over \(\Lambda^k_L\). We apply this to \(h(J)=J_e\) with \(e\in\Ed_0\). The difference of the two sums, and the same for \(\Lambda_L\) and a cube with side \(L+2r\) that contains the ends of all edges in \(\Eb(\Lambda_L)\), show that
\begin{equation}\label{eq:bdry}
 L^{-d}\sum_{e\in\bd\Lambda_L}J_e\to0\quad\text{and}\quad L^{-d}\sum_{x\in\Lambda_L\setminus\Lambda_L^k}\ \sum_{e\in\Ed_0+x}J_e\to0\qquad\text{almost surely.}
\end{equation}
With \(h(J)=J_e\bk{\sigma_e}^\#_{\beta J}\), \(e\in\Ed_0\), and \eqref{eq:bdry} we get \(L^{-d}\sum_{e\in E(\Lambda_L)}J_e\bk{\sigma_e}^\#_{\beta J}\to u(\beta)\) almost surely, for fixed \(\beta\). So almost surely this holds for all rational \(\beta>0\). The left side is nondecreasing in \(\beta\) and \(u\) is continuous, so it holds for all \(\beta>0\).

Let \(\Lambda=\Lambda_L\). We have \(\log Z^\free_{\Lambda,\beta J}=|\Lambda|\log2+\int_0^\beta\sum_{e\in E(\Lambda)}J_e\bk{\sigma_e}^\free_{\Lambda,sJ}\,ds\). By \eqref{eq:gks} \(\bk{\sigma_e}^\free_{\Lambda,sJ}\le\bk{\sigma_e}^\free_{sJ}\), and if \(e=e_0+x\) with \(e_0\in\Ed_0\) and \(x\in\Lambda_L^k\), then \(\bk{\sigma_e}^\free_{\Lambda,sJ}\ge\bk{\sigma_e}^\free_{B_k+x,sJ}\). By the ergodic theorem for the functions \(\int_0^\beta J_e\bk{\sigma_e}^\free_{sJ}ds\) and \(\int_0^\beta J_e\bk{\sigma_e}^\free_{B_k,sJ}ds\), \(e\in\Ed_0\), and by \eqref{eq:bdry}, almost surely
\[
 \int_0^\beta\sum_{e\in\Ed_0}\E\bigl[J_e\bk{\sigma_e}^\free_{B_k,sJ}\bigr]ds\ \le\ \liminf_L\frac{\log Z^\free_{\Lambda_L,\beta J}}{L^d}-\log2\ \le\ \limsup_L\frac{\log Z^\free_{\Lambda_L,\beta J}}{L^d}-\log2\ \le\ \int_0^\beta u(s)\,ds .
\]
As \(k\to\infty\) the left side tends to the right side by monotone convergence. This proves the claim for \(\#=\free\) and fixed \(\beta\), and almost surely for all rational \(\beta\). It extends to all \(\beta\), because \(L^{-d}\log Z^\free_{\Lambda_L,\beta J}\) is Lipschitz continuous in \(\beta\) with the constant \(L^{-d}\sum_{e\in E(\Lambda_L)}J_e\), which is bounded in \(L\) for almost every \(J\). Finally \(|\log Z^+_{\Lambda,\beta J}-\log Z^\free_{\Lambda,\beta J}|\le\beta\sum_{e\in\bd\Lambda}J_e\), and we use \eqref{eq:bdry}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mag}]
By \eqref{eq:gks}, for every \(J\) and \(x\) the function \(\beta\mapsto\bk{\sigma_x}^+_{\beta J}\) is nondecreasing and right-continuous. So \(m\) is nondecreasing and right-continuous. It is \(0\) on \((0,\beta_c)\). This proves the last statement. The first statement follows from the second one by dominated convergence, since \(m=0\) on \((0,\beta_c)\). So it remains to prove the second one.

Let \(\beta>\beta_c\), and let \(\beta_1\in(\beta_c,\beta)\). The event that \(\bk{\sigma_x}^+_{\beta_1J}>0\) for some \(x\) is translation invariant and has positive probability, so it has probability \(1\). By Lemma~\ref{le:fk}(i) and (iii), for almost every \(J\) there is an infinite cluster \(\phi^1_{\beta_1J}\)-almost surely. We fix a \(J\) with this property such that also \(\phi^0_{\beta J}=\phi^1_{\beta J}\), and such that \(\phi^1_{\beta J}\)-almost surely there is at most one infinite cluster. We write \(\phi=\phi^1_{\beta J}\) and \(\phi_{\beta'}=\phi^1_{\beta'J}\). First we show that \(\phi_{\beta'}(A)\to\phi(A)\) as \(\beta'\to\beta\) for every local event \(A\). It is enough to consider increasing \(A\). For finite \(\Lambda\) we have \(\phi^0_{\Lambda,\beta'J}(A)\le\phi^0_{\beta'J}(A)\le\phi_{\beta'}(A)\le\phi^1_{\Lambda,\beta'J}(A)\). The first and the last expression converge to \(\phi^0_{\Lambda,\beta J}(A)\) and \(\phi^1_{\Lambda,\beta J}(A)\) as \(\beta'\to\beta\), and these converge to the same limit \(\phi(A)\) as \(\Lambda\uparrow\Z^d\).

Fix \(x\in\Z^d\) and \(\varepsilon>0\). We choose \(R\) such that \(\phi_{\beta_1}(B_R\conn\infty)\ge1-\varepsilon\). The random-cluster measures are increasing in the couplings, so \(\phi_{\beta'}(B_R\conn\infty)\ge1-\varepsilon\) for all \(\beta'\ge\beta_1\). For \(m>R\) and \(y\in B_R\) let \(Y_m(y)\) be the event that \(x\conn\bd B_m\) and \(y\conn\bd B_m\), but \(x\nconn y\) in \(B_m\). If \(x\conn\bd B_m\) and \(B_R\conn\infty\), and if none of the events \(Y_m(y)\), \(y\in B_R\), occurs, then \(x\) is connected to a vertex \(y\in B_R\) in an infinite cluster, so \(x\conn\infty\). Hence
\[
 \phi_{\beta'}(x\conn\infty)\ \ge\ \phi_{\beta'}(x\conn\bd B_m)-\varepsilon-\sum_{y\in B_R}\phi_{\beta'}(Y_m(y)) .
\]
Let \(\beta'\to\beta\). The events on the right are local. So the lower limit of the left side is at least \(\phi(x\conn\bd B_m)-\varepsilon-\sum_y\phi(Y_m(y))\). As \(m\to\infty\), \(Y_m(y)\) decreases to the event that \(x\) and \(y\) are in different infinite clusters, which has probability \(0\) under \(\phi\). So the lower limit is at least \(\phi(x\conn\infty)-\varepsilon\), and with Lemma~\ref{le:fk}(i) we get \(\liminf_{\beta'\to\beta}\bk{\sigma_x}^+_{\beta'J}\ge\bk{\sigma_x}_{\beta J}^+\). The upper limit is at most \(\bk{\sigma_x}^+_{\beta J}\) by \eqref{eq:gks}.

Now let \(\nu\) be a weak limit point of the states \(\bk\cdot^+_{\beta'J}\) as \(\beta'\to\beta\). For an increasing local function \(f\) and finite \(\Lambda\) we have \(\bk f^+_{\beta'J}\le\bk f_{\Lambda,\beta'J}^+\to\bk f_{\Lambda,\beta J}^+\), so \(\nu(f)\le\bk f^+_{\beta J}\). So \(\nu\) is stochastically dominated by \(\bk\cdot_{\beta J}^+\), and it has the same expectations \(\nu(\sigma_x)=\bk{\sigma_x}^+_{\beta J}\). By a monotone coupling this implies \(\nu=\bk\cdot^+_{\beta J}\).
\end{proof}

\section{Covariant Gibbs states and metastates}\label{se:meta}

\subsection{Gibbs states with the energy of the plus state}

The next proposition is for fixed couplings. It is a version of a result of Lebowitz \cite{Le} without invariance.

\begin{proposition}\label{pr:class}
Let \(J\) be such that \(\phi_J^1\)-almost surely there is at most one infinite cluster. Let \(\mu\) be a Gibbs state for \(J\). Then \(\mu(\sigma_e)\le\bk{\sigma_e}_J^+\) for every edge \(e\) with \(J_e>0\). If there is equality for all these edges, then \(\mu=\lambda\bk\cdot_J^++(1-\lambda)\bk\cdot_J^-\) for some \(\lambda\in[0,1]\).
\end{proposition}
\begin{proof}
Let \(\sigma\) have the law \(\mu\). Given \(\sigma\), we open every edge \(e=xy\) with \(\sigma_x=\sigma_y\) with probability \(p_e\), independently, and close the edges with \(\sigma_x\ne\sigma_y\). Let \(\omega\) be the resulting configuration, let \(\bP_\mu\) be the joint law of \((\sigma,\omega)\), and let \(\phi_\mu\) be the law of \(\omega\). Then
\begin{equation}\label{eq:marg}
 \phi_\mu(\omega_e=1)=\tfrac12p_e\bigl(1+\mu(\sigma_e)\bigr).
\end{equation}
Let \(\Lambda\) be finite. We condition on the spins outside \(\Lambda\) and on the edges outside \(\Eb(\Lambda)\). Since \(\mu\) is a Gibbs state, the conditional probability of a configuration \((\sigma,\omega)\) on \(\Lambda\) and \(\Eb(\Lambda)\) is proportional to \(\prod_{e\in\Eb(\Lambda)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\) if \(\sigma\) is constant on the clusters of \(\omega\), and is \(0\) otherwise. This has two consequences. First, the conditional law of \(\omega\) on \(\Eb(\Lambda)\) is \(\phi_{\Lambda,J}^1(\,\cdot\mid D)\), where \(D\) is the event that no path of open edges in \(\Eb(\Lambda)\) connects two vertices outside \(\Lambda\) with different spins. This event is decreasing. By positive association the conditional law is dominated by \(\phi^1_{\Lambda,J}\). Letting \(\Lambda\uparrow\Z^d\) we get \(\phi_\mu\le\phi_J^1\). Second, given also \(\omega\), the signs of the clusters that contain no vertex outside \(\Lambda\) are independent and are \(\pm1\) with probability \(\frac12\). Since \(\Lambda\) is arbitrary, the signs of the finite clusters of \(\omega\) are independent and uniform, given \(\omega\) and the signs of the infinite clusters.

By \eqref{eq:marg}, Lemma~\ref{le:fk}(ii) and \(\phi_\mu\le\phi_J^1\) we get the first statement. Suppose now that there is equality for all edges with \(J_e>0\). We write \(\mu=\int\nu\,d\varrho(\nu)\), where \(\varrho\) is a probability measure on the extremal Gibbs states for \(J\) \cite[Theorem~7.26]{Ge}. By the first statement \(\nu(\sigma_e)=\bk{\sigma_e}_J^+\) for \(\varrho\)-almost every \(\nu\) and all \(e\) with \(J_e>0\). So \(\phi_\nu\) and \(\phi_J^1\) have the same one-edge probabilities, and since \(\phi_\nu\le\phi_J^1\) we get \(\phi_\nu=\phi_J^1\), as in the proof of Theorem~\ref{th:free}. It is therefore enough to show that an extremal Gibbs state \(\nu\) with \(\phi_\nu=\phi_J^1\) is \(\bk\cdot_J^+\) or \(\bk\cdot_J^-\).

By Lemma~\ref{le:fk}(iii) the probability that there is an infinite cluster is \(0\) or \(1\) under \(\phi_J^1\). If it is \(0\), then under \(\bP_\nu\) all clusters have independent uniform signs given \(\omega\), so \(\nu\) is determined by \(\phi_J^1\). This applies also to \(\bk\cdot_J^+\), because \(\bk\cdot_J^+\) is an extremal Gibbs state, and the corresponding law of \(\omega\) is \(\phi_J^1\) by Lemma~\ref{le:fk}(ii). So \(\nu=\bk\cdot_J^+\). If the probability is \(1\), then the infinite cluster is unique. Let \(s=\pm1\) be its sign. We claim that \(s\) is constant \(\bP_\nu\)-almost surely. Let \(A_+\) be the event that there is an infinite self-avoiding path of open edges on which \(\sigma_x=+1\) at all but finitely many vertices. Up to an event of probability \(0\), \(A_+=\{s=1\}\). The event \(A_+\) does not change if finitely many of the \(\sigma_x\) and \(\omega_e\) are changed, because we can omit a finite part of the path. Given \(\sigma\) the variables \(\omega_e\) are independent, so by the zero-one law of Kolmogorov \(\bP_\nu(A_+\mid\sigma)\in\{0,1\}\), where we use the version that is given by the product measure. If finitely many \(\sigma_x\) are changed, then the conditional law of \(\omega_e\) changes only for finitely many \(e\), so \(\bP_\nu(A_+\mid\sigma)\) does not change. So it is a tail-measurable function of \(\sigma\), and it is constant \(\nu\)-almost surely, because \(\nu\) is extremal \cite[Theorem~7.7]{Ge}. This proves the claim.

So under \(\bP_\nu\) the configuration \(\omega\) has the law \(\phi_J^1\), the infinite cluster has a constant sign, and the finite clusters have independent uniform signs given \(\omega\). Hence there are at most two such \(\nu\), one for each sign. For \(\nu=\bk\cdot_J^+\) we have \(\bk{\sigma_x}_J^+=\phi_J^1(x\conn\infty)\) for all \(x\), and this is positive for some \(x\). So the sign is \(+\) for \(\bk\cdot_J^+\), and it is \(-\) for \(\bk\cdot_J^-\).
\end{proof}

\subsection{The energy of a covariant Gibbs state}

\begin{proposition}\label{pr:cov}
Assume \textup{(A1)}, \textup{(A2)} and \textup{(A3)}, and let \(J\mapsto\mu_J\) be a covariant Gibbs state. Then for \(\Prob\)-almost every \(J\), \(\mu_J(\sigma_e)=\bk{\sigma_e}_J^+\) for all edges \(e\) with \(J_e>0\).
\end{proposition}
\begin{proof}
Let \(a_e=\min(J_e,1)\). For \(0\le s<1\) the couplings \(J-sa=(J_e-sa_e)\) are nonnegative.

\emph{Boxes with a small boundary energy.} We claim that for every \(L\) there is a finite set \(\Lambda'=\Lambda'_L(J)\supset\Lambda_L\), which is a measurable function of \(J\), such that
\begin{equation}\label{eq:small}
 \E\Bigl[\,|E(\Lambda')\setminus E(\Lambda_L)|+\sum_{e\in\bd\Lambda'}J_e\Bigr]=O(L^{d-1}).
\end{equation}
If \(\E J_e<\infty\) for all \(e\in\Ed_0\), we take \(\Lambda'=\Lambda_L\). Otherwise let \(K\) be as in (A3), and let \(\Lambda'\) be the union of the clusters \(\cC_K(x)\), \(x\in\Lambda_L\). Almost surely it is finite. Every edge \(e\in\bd\Lambda'\) has \(J_e\le K\), since the two ends of an edge with \(J_e>K\) are in the same cluster. Let \(V_L\) be the set of the vertices in \(\Lambda_L\) that are ends of edges in \(\bd\Lambda_L\). Let \(e\) be an edge in \(\bd\Lambda'\) or in \(E(\Lambda')\setminus E(\Lambda_L)\). We claim that \(e\) has an end in \(\bigcup_{z\in V_L}\cC_K(z)\). If \(e\) has an end \(v\in\Lambda'\setminus\Lambda_L\), then \(v\in\cC_K(x)\) for some \(x\in\Lambda_L\), and a path from \(x\) to \(v\) of edges with \(J_e>K\) contains a vertex \(z\in V_L\), so \(v\in\cC_K(z)\). Otherwise \(e\in\bd\Lambda'\), and its end in \(\Lambda'\) is in \(\Lambda_L\), while the other end is not in \(\Lambda_L\). So the first end is in \(V_L\). This proves the claim. Every vertex is an end of at most \((2r+1)^d\) edges. So the number of these edges is at most \((2r+1)^d\sum_{z\in V_L}|\cC_K(z)|\), and its expectation is at most \((2r+1)^d|V_L|\,\E|\cC_K(0)|=O(L^{d-1})\). Since \(J_e\le K\) on \(\bd\Lambda'\), this proves \eqref{eq:small}. Only stationarity and (A3) were used.

\emph{Convexity.} Fix \(J\), \(0<\delta<1\) and \(L\). For \(\eta\in\{\pm1\}^{\Z^d}\) let \(Z^\eta(s)\) be the partition function in \(\Lambda'\) with boundary condition \(\eta\) and with the couplings \(J-sa\) on \(\Eb(\Lambda')\), and let \(Z^\free(s)\) be the one with free boundary conditions. Then \(-\frac d{ds}\log Z^\eta(s)=\sum_{e\in\Eb(\Lambda')}a_e\bk{\sigma_e}^\eta_{\Lambda',J-sa}\), and this is nonincreasing in \(s\), because the second derivative of \(\log Z^\eta\) is a variance. We also have \(|\log Z^\eta(s)-\log Z^\free(s)|\le\sum_{e\in\bd\Lambda'}J_e\). So
\begin{align*}
 \sum_{e\in\Eb(\Lambda')}a_e\bk{\sigma_e}^\eta_{\Lambda',J}&\ \ge\ \frac1\delta\bigl(\log Z^\eta(0)-\log Z^\eta(\delta)\bigr)\ \ge\ \frac1\delta\bigl(\log Z^\free(0)-\log Z^\free(\delta)\bigr)-\frac2\delta\sum_{e\in\bd\Lambda'}J_e\\
 &\ =\ \frac1\delta\int_0^\delta\sum_{e\in E(\Lambda')}a_e\bk{\sigma_e}^\free_{\Lambda',J-sa}\,ds-\frac2\delta\sum_{e\in\bd\Lambda'}J_e .
\end{align*}
By GKS the last integrand is at least \(\sum_{e\in E(\Lambda_L)}a_e\bk{\sigma_e}^\free_{\Lambda_L,J-sa}\). We integrate over \(\eta\) with respect to \(\mu_J\). Since \(\mu_J\) is a Gibbs state for \(J\) and \(\Lambda'\) is fixed for given \(J\), the left side becomes \(\sum_{e\in\Eb(\Lambda')}a_e\mu_J(\sigma_e)\). Here the edges that are not in \(E(\Lambda_L)\) contribute at most \(|E(\Lambda')\setminus E(\Lambda_L)|+\sum_{e\in\bd\Lambda'}J_e\), because \(a_e\le1\) and \(a_e\le J_e\). We take the expectation over \(J\), divide by \(L^d\) and let \(L\to\infty\). Since \(\E[a_e\mu_J(\sigma_e)]\) is invariant under translations of \(e\), \eqref{eq:small} gives
\[
 \sum_{e\in\Ed_0}\E[a_e\mu_J(\sigma_e)]\ \ge\ \liminf_{L\to\infty}\frac1\delta\int_0^\delta L^{-d}\sum_{e\in E(\Lambda_L)}\E\bigl[a_e\bk{\sigma_e}^\free_{\Lambda_L,J-sa}\bigr]ds .
\]
Let \(k\ge r\). For all but \(O(L^{d-1})\) edges \(e\in E(\Lambda_L)\) we have \(e=e_0+x\) with \(e_0\in\Ed_0\) and \(B_k+x\subset\Lambda_L\), and then the expectation on the right is at least \(\E[a_{e_0}\bk{\sigma_{e_0}}^\free_{B_k,J-sa}]\) by GKS and stationarity. So
\[
 \sum_{e\in\Ed_0}\E[a_e\mu_J(\sigma_e)]\ \ge\ \frac1\delta\int_0^\delta\sum_{e\in\Ed_0}\E\bigl[a_e\bk{\sigma_e}^\free_{B_k,J-sa}\bigr]ds .
\]
We let \(\delta\downarrow0\). For given \(J\) the correlations in \(B_k\) are continuous in \(s\), so the right side tends to \(\sum_{e\in\Ed_0}\E[a_e\bk{\sigma_e}^\free_{B_k,J}]\). Then we let \(k\to\infty\) and use Theorem~\ref{th:free}:
\[
 \sum_{e\in\Ed_0}\E[a_e\mu_J(\sigma_e)]\ \ge\ \sum_{e\in\Ed_0}\E[a_e\bk{\sigma_e}^\free_J]=\sum_{e\in\Ed_0}\E[a_e\bk{\sigma_e}^+_J].
\]
By Proposition~\ref{pr:class} \(\mu_J(\sigma_e)\le\bk{\sigma_e}_J^+\) for almost every \(J\) if \(J_e>0\), and \(a_e>0\) if and only if \(J_e>0\). So for \(e\in\Ed_0\) almost surely \(J_e=0\) or \(\mu_J(\sigma_e)=\bk{\sigma_e}_J^+\). By covariance this holds for all edges.
\end{proof}

The boxes in this proof can also be used at zero temperature. A configuration \(\sigma\) is a ground state for \(J\) if no change of finitely many spins lowers the energy.

\begin{proposition}\label{pr:zero}
Assume \textup{(A1)} and \textup{(A3)}, and that \(J_e>0\) almost surely for all nearest-neighbour edges. Let \(J\mapsto\nu_J\) be a measurable map to \(\cM\), such that for \(\Prob\)-almost every \(J\), \(\nu_J\)-almost every \(\sigma\) is a ground state for \(J\), and \(\nu_{\tau_tJ}\) is the image of \(\nu_J\) under \(\tau_t\) for all \(t\). Then there is a constant \(\alpha\in[0,1]\) such that for \(\Prob\)-almost every \(J\) the measure \(\nu_J\) gives probability \(\alpha\) to \(\sigma\equiv+1\) and \(1-\alpha\) to \(\sigma\equiv-1\).
\end{proposition}
\begin{proof}
We follow \cite{WW}, with \(\Lambda'=\Lambda'_L(J)\) from the last proof instead of a cube. (A2) is not needed for \eqref{eq:small}, and it holds here, since \(\G_J\) is connected. Let \(\sigma\) be a ground state for \(J\), and let \(\sigma'\) be equal to \(+1\) in \(\Lambda'\) and equal to \(\sigma\) outside. Since \(\sigma'\) does not have a lower energy than \(\sigma\), and since \(\sigma'_e=1\) for \(e\in E(\Lambda')\),
\[
 \sum_{e\in\Eb(\Lambda')}J_e(1-\sigma_e)\ \le\ \sum_{e\in\Eb(\Lambda')}J_e(1-\sigma'_e)\ \le\ 2\sum_{e\in\bd\Lambda'}J_e .
\]
We keep only the edges in \(E(\Lambda_L)\) on the left side, integrate with respect to \(\nu_J\) and take the expectation. By \eqref{eq:small} the result is \(O(L^{d-1})\). By covariance \(\E[J_e\nu_J(\sigma_e=-1)]\) depends only on the translation class of \(e\), and \(E(\Lambda_L)\) contains at least \(L^d/2\) edges of each class if \(L\) is large. So this expectation is \(0\) for every \(e\). Hence for almost every \(J\) we have \(\sigma_e=1\) for all \(e\) with \(J_e>0\), \(\nu_J\)-almost surely, and \(\sigma\) is constant. The probability of \(\sigma\equiv+1\) under \(\nu_J\) is a translation-invariant function of \(J\), so it is almost surely constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:meta}]
(i) is the special case of (ii) in which \(\kappa_J\) is a unit mass. Indeed, if \(\bk\cdot_J^+\ne\bk\cdot^-_J\), then the image of \(\rho\) is a unit mass only if \(\rho\) is one, and if the two states agree, then every \(\lambda\) can be used. By ergodicity one of these two cases holds for almost every \(J\).

(ii) Let \(\mu_J=\int\nu\,d\kappa_J(\nu)\). This is a covariant Gibbs state. By Proposition~\ref{pr:cov} \(\mu_J(\sigma_e)=\bk{\sigma_e}_J^+\) for almost every \(J\) and all \(e\) with \(J_e>0\). By the first statement of Proposition~\ref{pr:class}, applied to \(\nu\), the same equality holds for \(\kappa_J\)-almost every \(\nu\). By the second statement \(\kappa_J\)-almost every \(\nu\) is of the form \(\lambda\bk\cdot_J^++(1-\lambda)\bk\cdot_J^-\). The event that \(\bk{\sigma_x}_J^+>0\) for some \(x\) is translation invariant, so it has probability \(0\) or \(1\). If it has probability \(0\), then \(\bk\cdot_J^+=\bk\cdot_J^-\), because then the infinite cluster in the proof of Proposition~\ref{pr:class} does not exist, and any \(\rho\) can be used. If it has probability \(1\), then \(\lambda=\frac12(1+\nu(\sigma_x)/\bk{\sigma_x}_J^+)\) for every \(x\) with \(\bk{\sigma_x}_J^+>0\), so \(\lambda\) is determined by \(\nu\) and \(J\). Let \(\rho_J\) be the law of \(\lambda\) under \(\kappa_J\). It is a measurable function of \(J\), and \(\rho_{\tau_tJ}=\rho_J\) for all \(t\) and almost every \(J\), because \(\kappa_J\) and \(\bk\cdot_J^\pm\) are covariant. By ergodicity \(\rho_J\) is almost surely equal to a fixed measure \(\rho\).
\end{proof}

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}